\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[paperwidth=7in,paperheight=10in,inner=.8in,outer=.8in,top=.8in,bottom=.85in]{geometry}
\usepackage{microtype}
\usepackage{booktabs,array,longtable}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue,bookmarksnumbered]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\CC}{\mathbb C}

\newcommand{\pa}{\partial}

\newcommand{\id}{\operatorname{id}}

\newcommand{\Der}{\operatorname{Der}}

\newcommand{\wt}{\operatorname{wt}}

\newcommand{\fm}{\mathfrak m}
\newcommand{\cS}{\mathcal S}
\newcommand{\cE}{\mathcal E}

\newcommand{\inn}{\operatorname{in}}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\FF}{\mathbb F}
\newcommand{\degt}{\deg_t}
\hypersetup{pdftitle={Sharp degree bounds for negative-weight derivations of graded Artinian algebras},pdfauthor={David Ganz}}

\title{Sharp degree bounds for negative-weight derivations\\ of graded Artinian algebras:\\ a proof of the optimal generalized Halperin conjecture}
\author{David Ganz}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $A=k[x_1,\dots,x_n]/I$ be an Artinian quotient by a proper homogeneous ideal for positive integer weights of maximum $W$, over a field of characteristic zero. Write $\alpha$ and $\beta$ for the least and greatest degrees of minimal homogeneous generators of $I$, $\mu$ for their number and $\tau$ for the number of distinct degrees. For $s>0$, a nonzero derivation of weight $-s$ forces both $\alpha\le(\tau-1)(W-s)$ and $W\alpha\le(W-s)\beta$. The proof compares degrees in the exponential of a lifted derivation and descends through the generator degrees.

The first inequality proves the optimal generalized Halperin conjecture of Chen and Yau, with threshold $(\mu-1)(W-1)$ attained in two variables for $\mu\ge3$ and $W\ge2$. For each $n\ge2$, $W\ge2$, $1\le s<W$ and $\tau\ge3$, suitable weights and monomial ideals realize equality in both inequalities. For monomial ideals we also prove $\alpha\le(\mu-n+1)(W-s)$ in the presence of such a derivation, with equality possible for every $\mu\ge n+1$ in the stated range of $n,W,s$. The optimal bound at fixed $n\ge3$ and $\mu>n$ remains open for general ideals. We also describe negative derivations in two variables and give applications to singularity algebras, positive characteristic and rational fibrations.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Negative-weight derivations}
Let $k$ be a field and let $P=k[x_1,\dots,x_n]$ carry the grading in which $x_j$ has weight $w_j\in\ZZ_{>0}$. A polynomial is \emph{weighted homogeneous of weight $q$} if it is a linear combination of monomials $x^c=\prod_jx_j^{c_j}$ with $\sum_jc_jw_j=q$. If $I\subseteq P$ is generated by weighted homogeneous polynomials, then $A=P/I=\bigoplus_{q\ge0}A_q$ is a graded algebra, and its derivations split by weight: a $k$-linear derivation $\delta$ of $A$ has weight $-s$ if $\delta(A_q)\subseteq A_{q-s}$ for all $q$. The Euler derivation $\sum_jw_jx_j\pa/\pa x_j$ has weight zero and acts on $A_q$ as multiplication by $q$, so derivations of weight zero always exist when $A\neq k$. Derivations of negative weight are a different matter. They lower degree, and when $A$ is Artinian they are rare.

The question of when a graded Artinian algebra has no nonzero derivation of negative weight arose independently in rational homotopy theory and in singularity theory.

\emph{Halperin's conjecture.} In 1976 Halperin conjectured that the rational Serre spectral sequence of every fibration $X\to E\to B$ of simply connected spaces collapses at $E_2$ when the fibre $X$ is rationally elliptic with positive Euler characteristic \cite[\S39, Problem~1, p.~516]{FHT}. For such $X$ the rational cohomology is a complete intersection $\QQ[y_1,\dots,y_n]/(f_1,\dots,f_n)$ on generators of even degree \cite[Proposition~32.16]{FHT}, and Meier \cite[Theorem~A]{Meier} proved that collapse for all orientable fibrations with fibre $X$ is equivalent to the vanishing of all negative-degree derivations of $H^*(X;\QQ)$. One direction of Meier's argument \cite[Lemma~2.5(a)]{Meier} needs no ellipticity at all: for any simply connected $X$ of finite rational type, if $H^*(X;\QQ)$ has no derivation of negative degree, then every orientable fibration with fibre $X$ has collapsing rational Serre spectral sequence. Thomas \cite[Theorem~3]{Thomas} proved Halperin's conjecture for at most two even generators, Lupton \cite{Lupton90} for three, Shiga and Tezuka \cite[Theorem~A]{ST} for homogeneous spaces $G/U$ of equal rank, Markl \cite[Theorem~3]{Markl} for relations homogeneous in the standard grading, Papadima and P\u{a}unescu \cite{PP} in a reduced case, and Kennard and Wu \cite{KW} in formal dimension at most $20$, extending the bound $16$ of Amann and Kennard \cite{AmannKennard}. Lupton's survey \cite{Lupton98} discusses many equivalent forms.

\emph{Yau's conjecture.} For a weighted homogeneous polynomial $f$ with an isolated singularity, the moduli algebra $P/(f,\pa f/\pa x_1,\dots,\pa f/\pa x_n)$ determines the singularity by the Mather--Yau theorem \cite{MY}. Yau conjectured that this algebra has no derivation of negative weight; assuming this, Xu and Yau \cite[Theorem~B]{XY} characterized quasi-homogeneous singularities through the Lie algebra of derivations of the moduli algebra. The conjecture was proved for $n\le3$ by H.~Chen, Xu and Yau \cite{CXY}, for $n=4$ by H.~Chen \cite{Chen95}, under weight conditions by Yau and Zuo \cite{YZ}, for large degree by B.~Chen and Yau \cite[Theorem~1.5]{CY}, and in general in 2026, independently, by B.~Chen, Liu, Yau and Zuo \cite[Theorem~1.1]{CLYZ} and by Ma \cite{MaYau}.

\emph{Beyond complete intersections.} H.~Chen, Yau and Zuo \cite{CYZ} observed that the vanishing question makes sense for every graded Artinian quotient $A=P/(f_1,\dots,f_m)$ with $m\ge n$, and that it is relevant topologically, because Meier's Lemma~2.5(a) applies to fibres that are not elliptic. Without the complete intersection hypothesis vanishing can fail (Example~\ref{ex:CY} below), so a degree hypothesis is needed. Chen, Yau and Zuo proved \cite[Main Theorem~A]{CYZ} that if $n\ge2$, the weights are ordered $w_1\ge w_2\ge\dots\ge w_n$, and every $d_i=\deg f_i$ exceeds $(m-1)(w_1w_2)^{n-1}$, then $A$ has no nonzero negative-weight derivation. B.~Chen and Yau then conjectured the optimal form of this statement.

\begin{question}[{Chen--Yau, optimal generalized Halperin conjecture \cite[Conjecture~1.7]{CY}}]\label{conj:CY}
Let $k$ have characteristic zero, let $P=k[x_1,\dots,x_n]$ have positive integer weights $w_1\ge\dots\ge w_n$, and let $f_1,\dots,f_m$ be weighted homogeneous polynomials of degrees greater than $(m-1)(w_1-1)$ such that $A=P/(f_1,\dots,f_m)$ is Artinian. Then $A$ has no nonzero negative-weight derivation.
\end{question}

Chen and Yau showed by an explicit family \cite[Example~1.8]{CY} that the constant $(m-1)(w_1-1)$ could not be lowered in general; we recall the family in Example~\ref{ex:CY}.

\subsection{Main results}
Throughout, $W=\max_jw_j$, $g=\gcd(w_1,\dots,w_n)$, and $\fm=(x_1,\dots,x_n)$. For a homogeneous ideal $I\subseteq\fm$ with $A=P/I$ Artinian we write $\alpha(I)$ for the least degree of a nonzero element of $I$, $\mu(I)$ for the number of elements of a minimal homogeneous generating set, $\tau(I)$ for the number of \emph{distinct} degrees occurring in a minimal homogeneous generating set, $\beta(I)$ for the largest such degree, and $\sigma(A)$ for the largest $q$ with $A_q\neq0$. These are invariants of $I$ (Section~\ref{sec:prelim}). Always $\tau\le\mu$ and $\alpha\le\beta$.

\begin{mainthm}[Theorem~\ref{thm:A}]\label{mt:A}
Conjecture~\ref{conj:CY} is true. More precisely, let $k$ have characteristic zero and let $f_1,\dots,f_m$ be nonzero weighted homogeneous polynomials of positive degrees $d_1,\dots,d_m$ with $P/(f_1,\dots,f_m)$ Artinian. If $d_i>(m-1)(W-1)$ for every $i$, then every derivation of $A$ of negative weight is zero.
\end{mainthm}

The proof yields more.

\begin{mainthm}[Theorems~\ref{thm:graph} and~\ref{thm:tau}]\label{mt:B}
Let $\operatorname{char}k=0$, $I\subseteq\fm$ homogeneous and $A=P/I$ Artinian.
\begin{enumerate}
\item For every $s\ge1$, if $\alpha(I)>(\tau(I)-1)(W-s)$ then $A$ has no nonzero derivation of weight $-s$.
\item If $\alpha(I)>(\tau(I)-1)(W-g)$ then $A$ has no nonzero derivation of negative weight.
\end{enumerate}
\end{mainthm}

Since $\tau(I)\le\mu(I)\le m$ for any homogeneous generating set of $m$ elements, $\alpha(I)$ is the least degree of a nonzero generator, and $W-g\le W-1$, Theorem~\ref{mt:B} implies Theorem~\ref{mt:A}. Theorem~\ref{thm:graph} sharpens part~(1) further, replacing $\tau-1$ by the length of the longest path in a graph on generator degrees and $W$ by the largest weight that a derivation of weight $-s$ can move. A second criterion depends only on the extreme degrees.

\begin{mainthm}[Theorem~\ref{thm:spread}]\label{mt:C}
Let $\operatorname{char}k=0$. If $W\alpha(I)>(W-g)\beta(I)$, then $A=P/I$ has no nonzero negative-weight derivation. More precisely $\Der_k(A)_{-s}=0$ whenever $W\alpha(I)>(W-s)\beta(I)$.
\end{mainthm}

For Jacobian algebras Theorem~\ref{mt:C} gives vanishing when $g\deg f>W^2-(W-g)\min_jw_j$, which contains the bound $\deg f>W^2-W+1$ of \cite[Theorem~1.5]{CY} (Corollary~\ref{cor:jacobian}). It applies verbatim to $k$-th Tjurina algebras $P/(f,\fm^kJ(f))$ (Corollary~\ref{cor:tjurina}), and it is stable under powers and products of ideals (Corollary~\ref{cor:powers}).

The following statement separates sharpness at fixed $\tau$ from optimization at fixed $\mu$. In both problems the weight vector varies subject to its prescribed maximum.

\begin{mainthm}[Theorems~\ref{thm:optimal} and~\ref{thm:sharp-all}]\label{mt:D}
Let $\operatorname{char}k=0$.
\begin{enumerate}
\item For all integers $r\ge2$, $W\ge2$, $1\le s\le W-1$ and $n\ge2$ there is a monomial ideal $I$ in $n$ variables of maximal weight $W$ with $\tau(I)=r+1$, $\alpha(I)=r(W-s)$ and $\Der_k(P/I)_{-s}\neq0$; for $n=2$ one can also take $\mu(I)=r+1$. The examples with weights $(W,1,\ldots,1)$ also satisfy $\beta(I)=rW$, giving equality in the weight-specific bounds of Theorems~\ref{mt:B} and~\ref{mt:C}. Taking $s=1$ and scaling all weights gives equality in the gcd bounds for $g\mid W$ and $W\ge 2g$.
\item If $\mu(I)\le2$ or if all weights are equal, then $A=P/I$ has no nonzero negative-weight derivation.
\item Consequently, for $m\ge1$ and $W\ge1$, allowing $n$ to vary, the largest initial degree of an Artinian quotient with $\mu=m$, maximal weight $W$ and a nonzero negative-weight derivation equals $(m-1)(W-1)$ when $m\ge3$ and $W\ge2$, and no such quotient exists otherwise. The constant in Conjecture~\ref{conj:CY} is therefore optimal exactly in the range where it is not vacuous.
\item Equality $W\alpha=(W-1)\beta$ in Theorem~\ref{mt:C} occurs for algebras with nonzero negative derivations, so Theorem~\ref{mt:C} is sharp as well.
\end{enumerate}
\end{mainthm}

With $n$ fixed, Theorem~\ref{thm:fixedmon} gives the exact maximum $(\mu-n+1)(W-s)$ for monomial ideals when $n\ge2$, $1\le s<W$ and $\mu\ge n+1$. Its proof counts the mixed monomials needed to carry a pure power to a relation independent of the moving variable. The corresponding optimization for general ideals is Question~\ref{q:refined}.

In two variables everything can be made explicit.

\begin{mainthm}[Theorem~\ref{thm:two}]\label{mt:E}
Let $\operatorname{char}k=0$, $P=k[x,y]$ with weights $W>w$, and $A=P/I$ Artinian. Every negative-weight derivation of $A$ is induced by $c\,y^e\pa/\pa x$ with $ew<W$. The set of $e$ for which $y^e\pa_x$ induces a nonzero derivation is an interval $[e_0,c(I)-1]\cap\{e:ew<W\}$, where $c(I)=\min\{c:y^c\in I\}$; each $\Der_k(A)_{-s}$ has dimension at most one, and $\Der_k(A)_{<0}$ is abelian. If $\Der_k(A)_{<0}\neq0$ then $\tau(I)\ge3$. A monomial ideal with staircase $x^{a_0},x^{a_1}y^{b_1},\dots,y^{b_r}$ has a negative derivation if and only if $\max_k(b_{k+1}-b_k)<\min(b_r,W/w)$, and the equality cases $\alpha=(\tau-1)(W-s)$ are exactly the ideals with $b_k=ke$ for all $k$, $ew=W-s$ and $r\ge2$.
\end{mainthm}

In positive characteristic the picture changes completely.

\begin{mainthm}[Theorems~\ref{thm:charp-counter} and~\ref{thm:charp}]\label{mt:F}
Let $\operatorname{char}k=p>0$.
\begin{enumerate}
\item For every $n\ge2$, every $m\ge n$ and every $B$, there is a monomial ideal $I$ in $n$ variables with $\mu(I)=m$, $\alpha(I)>B$ and $\Der_k(P/I)_{<0}\neq0$. Hence Conjecture~\ref{conj:CY} fails in every positive characteristic, for every threshold.
\item If $p>\sigma(A)+W$ and $\alpha(I)>(\tau(I)-1)(W-g)$, then $\Der_k(A)_{<0}=0$. The condition $p>\sigma(A)+W$ cannot be replaced by $p\ge\sigma(A)+W$.
\end{enumerate}
\end{mainthm}

Finally, Section~\ref{sec:top} translates the results through Meier's criterion: for every simply connected space $X$ whose rational cohomology is evenly graded and isomorphic to $\QQ[y_1,\dots,y_n]/I$ with $\deg y_j=2w_j$ and $\alpha(I)>(\tau(I)-1)(W-g)$, every orientable fibration with fibre $X$ has collapsing rational Serre spectral sequence (Corollary~\ref{cor:collapse}). Such $X$ need not be elliptic. At the boundary of the bound there are formal spaces $X$ and fibrations $X\to E\to S^3$ whose spectral sequences do not collapse (Corollary~\ref{cor:noncollapse}).

\subsection{The method}
Let $\delta$ be a nonzero derivation of $A=P/I$ of weight $-s<0$. Lift it to a derivation $D$ of $P$ of the same weight with $D(I)\subseteq I$. Being of negative weight, $D$ is locally nilpotent, so in characteristic zero $\Phi=\exp(tD)\colon P\to P[t]$ is a homomorphism of $k$-algebras. Assign to each variable the slope $b_j/w_j$, where $b_j=\deg_t\Phi(x_j)$, and let $\lambda$ be the largest slope. Then $\deg_t\Phi(g)\le\lambda\deg g$ for every weighted homogeneous $g$, and the \emph{defect} $e_i=d_i-\deg_t\Phi(f_i)/\lambda$ of each generator is nonnegative. Two facts drive the proof.
\begin{enumerate}
\item Some generator has defect zero. This is where Artinianness enters: for the variable $x_j$ of largest slope, an identity $x_j^N=\sum_ih_if_i$ forces equality in the slope bound for one $f_i$.
\item Defects grow by at most $1/\lambda-s\le W-s$ along a descending chain of generators. Writing $Df_i=\sum_jh_{ij}f_j$ and using $\pa_t\Phi=\Phi\circ D$, a generator with $\deg_t\Phi(f_i)>0$ passes to a generator of strictly smaller degree whose defect is at most $e_i+1/\lambda-s$.
\end{enumerate}
The chain ends at a generator $f_\ell$ with $Df_\ell=0$, whose defect is its full degree. Starting from a generator of defect zero and taking at most $\tau-1$ steps gives $d_\ell\le(\tau-1)(W-s)$. This is the whole argument for Theorem~\ref{mt:B}, and it occupies Sections~\ref{sec:exp}--\ref{sec:main}.

The descent is a weighted analogue of the auxiliary weights of H.~Chen \cite{Chen} and Chen--Yau--Zuo \cite{CYZ}. There, a negative derivation is used to build a new weight type on monomials, and the proof descends in relation degree after coordinate changes. Here the $t$-degree of the exponential orbit plays the role of the auxiliary weight, no coordinate change is needed, and the descent is controlled by a single number $\lambda$. Scaling of additive orbits also appears in Ma's proofs \cite{MaYau,MaHalperin}; the specific defect bookkeeping above is what produces the constant $W-s$ per step.

\subsection{Relation to recent work and priority}
The following recent results bear on the statements above, and we record exactly what each covers.
\begin{itemize}
\item B.~Chen, Liu, Yau and Zuo \cite[Theorem~1.1]{CLYZ} prove vanishing for every finite-dimensional Jacobian algebra $P/(\pa f/\pa x_1,\dots,\pa f/\pa x_n)$ in characteristic zero, and Ma \cite{MaYau} proves the same for moduli algebras of isolated weighted homogeneous hypersurface singularities over $\CC$. These are complete intersections given by gradients. Our Corollary~\ref{cor:jacobian} only recovers the older large-degree case.
\item Ma \cite[Main Theorem~A]{MaHalperin} proves vanishing for every weighted Artinian \emph{complete intersection} in characteristic zero, and hence Halperin's conjecture, and in positive characteristic $p>\dim_kA$ \cite[Main Theorem~B]{MaHalperin}. For $m=n$ this is stronger than Theorems~\ref{mt:A} and~\ref{mt:B}. Ma's paper does not treat quotients by more than $n$ relations, where vanishing genuinely needs a degree bound, and it does not address Conjecture~\ref{conj:CY}.
\item Aleksandrov \cite{Aleksandrov} proposed a proof of vanishing for positively graded Artinian complete intersections; Chen, Liu, Yau and Zuo \cite[p.~3, footnote~1]{CLYZ} and Ma \cite{MaHalperin} point out a gap in Section~8 of that paper. Nothing below depends on it.
\item Liu, Yau and Zuo \cite{LYZ} prove vanishing for weighted homogeneous new moduli algebras (quotients by $f$, its partial derivatives and its Hessian), deducing it from \cite{CLYZ}.
\end{itemize}
To our knowledge Conjecture~\ref{conj:CY} for $m>n$ has not been proved elsewhere.

\emph{Related problems.} Negative-weight derivations appear in several neighbouring questions. Wahl \cite{Wahl82} showed that quasihomogeneous normal surface singularities admit no derivations of negative weight (see \cite[Introduction]{GS} for the precise references), and conjectured that every quasihomogeneous isolated normal singularity admits a positive grading without negative derivations; Granger and Schulze \cite{GS} confirmed this for quasihomogeneous isolated complete intersection singularities of order at least three or embedding dimension at most five, and gave counterexamples in every embedding dimension larger than five, and B.~Chen, H.~Chen, Yau and Zuo \cite{CCYZ} proved a generalized form for positive-dimensional isolated singularities. Yau algebras and their variants were studied in \cite{SY,Yau83,Yau91,CHYZ,HYZkth,LY,MYZnew,MYZhess,HMYZ}, the starting point being Saito's characterization of quasi-homogeneity \cite{Saito} and the Mather--Yau theorem \cite{MY}. On the topological side, positively elliptic spaces were introduced by Halperin \cite{Halperin77}; Smith \cite{Smith} studied which complete intersections are cohomology rings of spaces; Borel's computation \cite{Borel} of the cohomology of homogeneous spaces $G/U$ of equal rank provides the classical examples to which the theorem of Shiga and Tezuka applies; Amann \cite{Amann13} studied formality of homogeneous spaces; Hauschild \cite{Hauschild} related Halperin's conjecture to discriminants and resultants; and Aleksandrov \cite{AleksandrovVF} studied vector fields on zero-dimensional complete intersections. General background on rational models is in \cite{FHT,FOT}, on locally nilpotent derivations in \cite{Freudenburg}, and on monomial ideals in \cite{HerzogHibi}. The refinements Theorems~\ref{mt:B}--\ref{mt:F}, the two-variable description, and the characteristic-$p$ results are new as far as we know, with the exceptions credited where they occur: the sharpness family of Example~\ref{ex:CY} is due to Chen and Yau, the case $m=n$ is covered by \cite{MaHalperin}, and the elementary facts in Lemma~\ref{lem:basic} are standard.

\subsection{Organization}
Section~\ref{sec:prelim} fixes notation and the elementary facts on graded Artinian algebras, generators and derivations. Section~\ref{sec:exp} constructs the exponential of a negative-weight derivation and proves the slope bound. Section~\ref{sec:descent} proves the zero-defect lemma and the descent theorem. Section~\ref{sec:main} deduces Theorems~\ref{mt:A}--\ref{mt:C} and compares them with earlier bounds. Section~\ref{sec:sharp} proves optimality, and Section~\ref{sec:two} treats two variables completely. Section~\ref{sec:charp} is devoted to positive characteristic, Section~\ref{sec:apps} to applications to algebras from singularity theory and to operations on ideals, Section~\ref{sec:nonneg} to derivations of nonnegative weight, and Section~\ref{sec:top} to rational homotopy theory. Section~\ref{sec:comp} reports an exact machine check of the statements on more than a thousand examples, and Section~\ref{sec:open} lists open problems, including a conjectural strengthening of Conjecture~\ref{conj:CY} that depends on the number of variables and a partial result (Proposition~\ref{prop:tau2-reduced}) for ideals with two generator degrees. Appendix~\ref{app:tables} tabulates the negative derivations of the Chen--Yau families.
\section{Graded Artinian quotients and their derivations}\label{sec:prelim}

\subsection{Weighted polynomial rings}
Fix a field $k$, integers $n\ge1$ and $w_1,\dots,w_n\ge1$, and let $P=k[x_1,\dots,x_n]$ with $\wt(x_j)=w_j$. For $c\in\ZZ_{\ge0}^n$ put $x^c=\prod_jx_j^{c_j}$ and $\wt(x^c)=\sum_jc_jw_j$. Let $P_q$ be the span of the monomials of weight $q$, with $P_q=0$ for $q<0$. Then $P=\bigoplus_{q\ge0}P_q$, $P_0=k$, $P_pP_q\subseteq P_{p+q}$, and each $P_q$ is finite-dimensional. An element of $P_q$ is \emph{weighted homogeneous of weight} (or \emph{degree}) $q$; we write $\deg g=q$ for nonzero $g\in P_q$. Let
\[
 \cS=\Big\{\sum_jc_jw_j:c\in\ZZ_{\ge0}^n\Big\},\qquad \cS_+=\cS\setminus\{0\},
\]
so that $P_q\neq0$ if and only if $q\in\cS$. Put
\[
 W=\max_jw_j,\qquad g=\gcd(w_1,\dots,w_n),\qquad \fm=(x_1,\dots,x_n)=\bigoplus_{q>0}P_q .
\]
Then $\cS\subseteq g\ZZ$. We shall often use that the weight of a nonconstant monomial is at least $\min_jw_j\ge g$.

A \emph{homogeneous ideal} is an ideal generated by weighted homogeneous elements; equivalently $I=\bigoplus_q(I\cap P_q)$. We write $I_q=I\cap P_q$. For a homogeneous ideal $I\subseteq\fm$ the quotient $A=P/I$ is graded with $A_q=P_q/I_q$ and $A_0=k$. We write $\bar u$ for the image of $u\in P$ in $A$.

\begin{lemma}\label{lem:artinian}
For a homogeneous ideal $I\subseteq\fm$ the following are equivalent.
\begin{enumerate}
\item $\dim_kA<\infty$, that is, $A$ is Artinian.
\item $A_q=0$ for all sufficiently large $q$.
\item For every $j$ there is $N_j\ge1$ with $x_j^{N_j}\in I$.
\item $\fm^N\subseteq I$ for some $N$.
\end{enumerate}
If these hold, then every element of $\bigoplus_{q>0}A_q$ is nilpotent.
\end{lemma}

\begin{proof}
(1)$\Leftrightarrow$(2) because each $A_q$ is finite-dimensional. (2)$\Rightarrow$(3): $x_j^N$ has weight $Nw_j$, and $A_{Nw_j}=0$ for large $N$. (3)$\Rightarrow$(4): a monomial of ordinary degree at least $\sum_j(N_j-1)+1$ is divisible by some $x_j^{N_j}$. (4)$\Rightarrow$(2): a monomial of weight $q\ge NW$ has ordinary degree at least $q/W\ge N$, so $P_q\subseteq\fm^N\subseteq I$. Finally, if (2) holds and $u\in\bigoplus_{q>0}A_q$, then $u^N\in\bigoplus_{q\ge N}A_q=0$ for large $N$.
\end{proof}

When $A$ is Artinian and nonzero we put $\sigma(A)=\max\{q:A_q\neq0\}$, the \emph{socle degree} (or top degree) of $A$. Note that $\sigma(A)\ge0$ and $A_q=0$ for $q>\sigma(A)$.

\subsection{Minimal generators and the invariants $\alpha,\beta,\mu,\tau$}
The following graded Nakayama lemma is standard; we include the short proof.

\begin{lemma}\label{lem:nakayama}
Let $I\subseteq\fm$ be a homogeneous ideal. A family of weighted homogeneous elements of $I$ generates $I$ if and only if its image spans the graded vector space $I/\fm I$. Consequently every homogeneous generating set of $I$ contains a minimal one, all minimal homogeneous generating sets have the same number of elements in each degree $q$, namely $\dim_k(I/\fm I)_q$, and every minimal homogeneous generating set is finite.
\end{lemma}

\begin{proof}
If the family generates $I$, its image spans $I/\fm I$. Conversely suppose the image spans and let $J\subseteq I$ be the ideal generated by the family. We show $I_q\subseteq J$ by induction on $q$. For $u\in I_q$ there are $v$ in the span of the family with $u-v\in(\fm I)_q$, and $(\fm I)_q=\sum_jx_jI_{q-w_j}\subseteq J$ by induction. A homogeneous generating set maps onto a spanning set of $I/\fm I$, which contains a basis; the corresponding subfamily generates $I$ and is minimal. Finiteness follows from the Hilbert basis theorem together with the first statement, because $I/\fm I$ is a finitely generated module over $P/\fm=k$.
\end{proof}

\begin{definition}\label{def:invariants}
For a nonzero homogeneous ideal $I\subseteq\fm$ define
\begin{align*}
 \alpha(I)&=\min\{q:I_q\neq0\}, & \beta(I)&=\max\{q:(I/\fm I)_q\neq0\},\\
 \mu(I)&=\dim_k(I/\fm I), & \tau(I)&=\#\{q:(I/\fm I)_q\neq0\}.
\end{align*}
Thus $\mu(I)$ is the number of elements of a minimal homogeneous generating set, $\tau(I)$ the number of distinct degrees occurring in it, and $\alpha(I)$, $\beta(I)$ its smallest and largest degree.
\end{definition}

Indeed $(\fm I)_{\alpha(I)}=0$, so $\alpha(I)$ is the smallest degree of a minimal generator. Clearly $1\le\tau(I)\le\mu(I)$ and $g\le\alpha(I)\le\beta(I)$. If $f_1,\dots,f_m$ is any family of nonzero homogeneous generators of degrees $d_1,\dots,d_m$, then by Lemma~\ref{lem:nakayama} it contains a minimal generating family, so
\begin{equation}\label{eq:gen-compare}
 \mu(I)\le m,\qquad \tau(I)\le\#\{d_1,\dots,d_m\},\qquad \alpha(I)=\min_id_i,\qquad \beta(I)\le\max_id_i .
\end{equation}
The equality $\alpha(I)=\min_id_i$ holds because a nonzero element of $I$ of degree $\alpha(I)$ is a combination of generators of degree at most $\alpha(I)$.

\begin{lemma}\label{lem:basic}
Let $I\subseteq\fm$ be homogeneous with $A=P/I$ Artinian and nonzero.
\begin{enumerate}
\item $\mu(I)\ge n$, with equality if and only if a minimal generating family is a regular sequence.
\item $\beta(I)\le\sigma(A)+W$.
\item If $\bar x_j^{\,a}=0$ in $A$ with $a$ minimal, then $(a-1)w_j\le\sigma(A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $I$ is $\fm$-primary, so it has height $n$ and Krull's height theorem gives $\mu(I)\ge n$ \cite[Theorem~10.2]{Eisenbud}. If $\mu(I)=n$, the $n$ generators generate an ideal of height $n$ in the Cohen--Macaulay ring $P$ and hence form a regular sequence; the converse is the definition of a complete intersection. This part is standard and only used for orientation.

(2) Let $q\ge\sigma(A)+W+1$ and let $x^c$ be a monomial of weight $q$. Choose $j$ with $c_j\ge1$. Then $x^c=x_j\cdot x^{c-e_j}$ with $\wt(x^{c-e_j})=q-w_j\ge\sigma(A)+1$, so $x^{c-e_j}\in I$ and $x^c\in\fm I$. Hence $(I/\fm I)_q=0$.

(3) $\bar x_j^{\,a-1}\neq0$ has degree $(a-1)w_j$.
\end{proof}

We shall call $I$ (or $A$) a \emph{complete intersection} when $\mu(I)=n$. Lemma~\ref{lem:basic}(1) shows that the hypothesis $m\ge n$ in \cite{CYZ,CY} is automatic.

\subsection{Graded derivations}
Let $A$ be a graded $k$-algebra with $A_q=0$ for $q<0$. A $k$-linear derivation $\delta\colon A\to A$ \emph{has weight} $q\in\ZZ$ if $\delta(A_i)\subseteq A_{i+q}$ for all $i$. Write $\Der_k(A)_q$ for the space of such derivations and $\Der_k(A)_{<0}=\sum_{s>0}\Der_k(A)_{-s}$.

\begin{lemma}\label{lem:graded-split}
If $A$ is finite-dimensional, then $\Der_k(A)=\bigoplus_{q\in\ZZ}\Der_k(A)_q$.
\end{lemma}

\begin{proof}
Let $\pi_i\colon A\to A_i$ be the projections. For a derivation $\delta$ and $q\in\ZZ$ set $\delta_q=\sum_i\pi_{i+q}\circ\delta\circ\pi_i$. For homogeneous $a\in A_i$ and $b\in A_j$, the component of $\delta(ab)=\delta(a)b+a\delta(b)$ in degree $i+j+q$ is $\delta_q(a)b+a\delta_q(b)$, so $\delta_q$ is a derivation of weight $q$. Only finitely many $\delta_q$ are nonzero because $A$ is finite-dimensional, and $\delta=\sum_q\delta_q$. The sum is direct since the $\delta_q$ have disjoint supports on homogeneous components.
\end{proof}

Thus ``$A$ has no nonzero negative-weight derivation'' means $\Der_k(A)_{-s}=0$ for every $s\ge1$, and it is equivalent to $\Der_k(A)=\bigoplus_{q\ge0}\Der_k(A)_q$.

Every derivation $D$ of $P$ is determined by the values $D(x_j)$, and $D=\sum_jD(x_j)\pa/\pa x_j$. It has weight $-s$ if and only if $D(x_j)\in P_{w_j-s}$ for all $j$.

\begin{lemma}[Lifting]\label{lem:lift}
Let $I\subseteq\fm$ be homogeneous, $A=P/I$ and $s\in\ZZ$.
\begin{enumerate}
\item If $D$ is a derivation of $P$ of weight $-s$ with $D(I)\subseteq I$, then $D$ induces a derivation $\bar D$ of $A$ of weight $-s$, and $\bar D=0$ if and only if $D(x_j)\in I$ for all $j$.
\item Every $\delta\in\Der_k(A)_{-s}$ equals $\bar D$ for some derivation $D$ of $P$ of weight $-s$ with $D(I)\subseteq I$. One may take $D(x_j)$ to be any element of $P_{w_j-s}$ lifting $\delta(\bar x_j)$.
\item If $D$ preserves $I$, then so does $uD$ for every $u\in P$.
\end{enumerate}
Consequently $\Der_k(A)_{-s}\cong\{D\in\Der_k(P)_{-s}:D(I)\subseteq I\}\big/\{D\in\Der_k(P)_{-s}:D(x_j)\in I\ \forall j\}$.
\end{lemma}

\begin{proof}
(1) is clear, since a derivation of $A$ is determined by its values on the generators $\bar x_j$. For (2), choose $p_j\in P_{w_j-s}$ with $\bar p_j=\delta(\bar x_j)$ and let $D=\sum_jp_j\pa/\pa x_j$. The maps $u\mapsto\overline{D(u)}$ and $u\mapsto\delta(\bar u)$ are both $k$-derivations $P\to A$ (for the $P$-module structure through $P\to A$), and they agree on the $x_j$; hence they agree on $P$. For $u\in I$ we get $\overline{D(u)}=\delta(0)=0$, that is $D(u)\in I$. (3): $(uD)(v)=uD(v)\in I$ for $v\in I$. The final statement combines (1) and (2).
\end{proof}

\begin{lemma}[No constants]\label{lem:noconst}
Let $A=P/I$ be Artinian and nonzero, and let $\delta$ be a derivation of $A$. Let $u\in\bigoplus_{q>0}A_q$ and let $a\ge1$ be minimal with $u^a=0$. If $\delta(u)=c\in k$ and $a\cdot1_k\neq0$, then $c=0$. In particular, if $\operatorname{char}k=0$, or if $\operatorname{char}k=p>\sigma(A)+1$, then $\delta(u)\notin k^\times$ for every $u\in\bigoplus_{q>0}A_q$.
\end{lemma}

\begin{proof}
If $a=1$ then $u=0$ and $c=\delta(0)=0$. If $a\ge2$, applying $\delta$ to $u^a=0$ gives $a\,c\,u^{a-1}=0$, and $u^{a-1}\neq0$ forces $ac=0$, so $c=0$. For the last statement, $u$ is nilpotent by Lemma~\ref{lem:artinian}; writing $u=\sum_{q>0}u_q$, the element $u^{\sigma(A)+1}$ lies in $\bigoplus_{q>\sigma(A)}A_q=0$, so $a\le\sigma(A)+1<p$.
\end{proof}

\begin{corollary}\label{cor:lift-m}
Assume $\operatorname{char}k=0$ or $\operatorname{char}k=p>\sigma(A)+1$, let $s\ge1$ and $\delta\in\Der_k(A)_{-s}$. Then $\delta$ has a lift $D$ as in Lemma~\ref{lem:lift}(2) with $D(\fm)\subseteq\fm$, namely with $D(x_j)=0$ whenever $w_j\le s$. If moreover $s\ge W$, then $\delta=0$.
\end{corollary}

\begin{proof}
If $w_j<s$ then $P_{w_j-s}=0$. If $w_j=s$ then $\delta(\bar x_j)\in A_0=k$, so $\delta(\bar x_j)=0$ by Lemma~\ref{lem:noconst}, and we may take $D(x_j)=0$. If $w_j>s$ then $D(x_j)\in P_{w_j-s}\subseteq\fm$. If $s\ge W$, all $\delta(\bar x_j)$ vanish.
\end{proof}

\begin{lemma}\label{lem:weights-mod-g}
If $s\notin g\ZZ$ then $\Der_k(A)_{-s}=0$. More precisely, a lift $D$ with $D(\fm)\subseteq\fm$ of a derivation of weight $-s$ has $D(x_j)=0$ unless $w_j-s\in\cS_+$.
\end{lemma}

\begin{proof}
$D(x_j)\in P_{w_j-s}$, which is zero unless $w_j-s\in\cS$, and $D(x_j)\in\fm$ excludes $w_j-s=0$ unless $D(x_j)=0$. If $s\notin g\ZZ$ then $w_j-s\notin g\ZZ\supseteq\cS$.
\end{proof}

\begin{remark}\label{rem:euler}
The Euler derivation $E=\sum_jw_jx_j\pa/\pa x_j$ preserves every homogeneous ideal and induces on $A$ the weight-zero derivation $E|_{A_q}=q\cdot\id$. If $\delta$ has weight $q$ then $[E,\delta]=q\,\delta$. Thus in characteristic zero the weight grading of $\Der_k(A)$ is the eigenspace decomposition of $\operatorname{ad}E$, and the vanishing of negative-weight derivations says that $\operatorname{ad}E$ has nonnegative spectrum on $\Der_k(A)$. This is the form in which the condition enters the characterization of quasi-homogeneity of Xu and Yau \cite[Theorem~B]{XY} and the grading criterion of Liu, Yau and Zuo \cite{LYZ}.
\end{remark}

\begin{example}\label{ex:standard}
Suppose all weights equal $1$. A derivation of weight $-1$ lifts to $D=\sum_jc_j\pa/\pa x_j$ with $c_j\in k$, and Corollary~\ref{cor:lift-m} shows $c_j=0$ in characteristic zero. Hence every standard graded Artinian algebra in characteristic zero has $\Der_k(A)_{<0}=0$. The same holds when all weights are equal, by Lemma~\ref{lem:weights-mod-g} and Corollary~\ref{cor:lift-m}: a negative weight $-s$ must be a multiple of the common weight $W$, so $s\ge W$. This elementary observation is the case $W=g$ of Theorem~\ref{mt:B}; for complete intersections with equal weights it appears among the known cases listed in \cite[Section~1]{CY}.
\end{example}

\subsection{The Chen--Yau examples}
We recall the family that motivated Conjecture~\ref{conj:CY}, in a form that will be generalized in Section~\ref{sec:sharp}.

\begin{example}[{Chen--Yau \cite[Example~1.8]{CY}}]\label{ex:CY}
Let $\operatorname{char}k=0$, $W\ge2$ and $m\ge3$. Let $P=k[x,y]$ with $\wt(x)=W$, $\wt(y)=1$, and
\[
 I=(x,y^{W-1})^{m-1}=\big(x^{m-1-j}y^{j(W-1)}:0\le j\le m-1\big).
\]
These $m$ monomials form the minimal generating set; their degrees are $(m-1)W-j$ for $0\le j\le m-1$, so
\[
 \mu(I)=\tau(I)=m,\qquad \alpha(I)=(m-1)(W-1),\qquad \beta(I)=(m-1)W .
\]
The quotient is Artinian since $x^{m-1},y^{(m-1)(W-1)}\in I$. The derivation $D=y^{W-1}\pa/\pa x$ has weight $-1$ and
\[
 D\big(x^{m-1-j}y^{j(W-1)}\big)=(m-1-j)\,x^{m-2-j}y^{(j+1)(W-1)},
\]
which is a multiple of the next generator (or zero for $j=m-1$). So $D(I)\subseteq I$. Since $m-1\ge2$, the element $D(x)=y^{W-1}$ has degree $W-1<\alpha(I)$, so $y^{W-1}\notin I$ and $D$ induces a nonzero derivation of weight $-1$ on $A$. Thus all generators have degree at least $(m-1)(W-1)$, equality holds for one of them, and a negative derivation exists. In Chen and Yau's formulation the weights are $w_1,w_2$ with $aw_2=w_1-1$; the case $w_2=1$ is the one displayed.
\end{example}

The example shows that the strict inequality in Conjecture~\ref{conj:CY} cannot be weakened, for every $W\ge2$ and $m\ge3$. It also attains equality in Theorem~\ref{mt:C}: $W\alpha=W(m-1)(W-1)=(W-1)\beta$.
\section{The exponential of a negative-weight derivation}\label{sec:exp}

In this section $\operatorname{char}k=0$, except in Remark~\ref{rem:exp-charp}. We fix $s\ge1$ and a nonzero derivation $D$ of $P$ of weight $-s$ with $D(\fm)\subseteq\fm$. By Corollary~\ref{cor:lift-m}, every nonzero derivation of weight $-s$ of an Artinian quotient $A=P/I$ has such a lift with $D(I)\subseteq I$, and the lift is nonzero.

\subsection{Local nilpotency}
\begin{lemma}\label{lem:locnil}
Let $u\in P_q$ with $q\ge1$ and let $\ell\ge0$. If $D^\ell u\neq0$, then $\ell s<q$. In particular $D^\ell u=0$ for $\ell\ge q/s$, and $D$ is locally nilpotent on $P$.
\end{lemma}

\begin{proof}
$D^\ell u$ has weight $q-\ell s$. Since $u\in\fm$ and $D(\fm)\subseteq\fm$, also $D^\ell u\in\fm$, and $\fm$ contains no nonzero element of weight $\le0$. Constants are killed by $D$.
\end{proof}

\subsection{The exponential homomorphism}
Let $t$ be a new variable. For $u\in P$ define
\[
 \Phi(u)=\exp(tD)u=\sum_{\ell\ge0}\frac{D^\ell u}{\ell!}\,t^\ell\in P[t],
\]
a finite sum by Lemma~\ref{lem:locnil}.

\begin{proposition}\label{prop:exp}
\begin{enumerate}
\item $\Phi\colon P\to P[t]$ is a homomorphism of $k$-algebras.
\item $\Phi(u)|_{t=0}=u$; in particular $\Phi$ is injective.
\item $\pa_t\Phi(u)=\Phi(Du)$ for all $u\in P$.
\item If $J\subseteq P$ is an ideal with $D(J)\subseteq J$, then $\Phi(J)\subseteq J[t]$.
\item If $u\in P_q$, then the coefficient of $t^\ell$ in $\Phi(u)$ lies in $P_{q-\ell s}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Linearity is clear and $\Phi(1)=1$. The Leibniz rule iterates to $D^\ell(uv)=\sum_{a+b=\ell}\binom{\ell}{a}D^au\,D^bv$, hence
\[
 \frac{D^\ell(uv)}{\ell!}=\sum_{a+b=\ell}\frac{D^au}{a!}\cdot\frac{D^bv}{b!},
\]
which is the coefficient of $t^\ell$ in $\Phi(u)\Phi(v)$. (2) is immediate, and injectivity follows. (3) $\pa_t\Phi(u)=\sum_{\ell\ge1}D^\ell u\,t^{\ell-1}/(\ell-1)!=\sum_{\ell\ge0}D^\ell(Du)\,t^\ell/\ell!$. (4) $D^\ell(J)\subseteq J$ for all $\ell$. (5) $D^\ell u$ has weight $q-\ell s$.
\end{proof}

Geometrically, $\Phi$ is the coaction of the algebraic action of the additive group $\Ga$ on affine space $\mathbb A^n$ generated by the locally nilpotent derivation $D$; see Freudenburg's monograph \cite{Freudenburg} for this dictionary. Property~(4) says that the closed subscheme $V(J)$ is $\Ga$-stable, and property~(5) says that the action is compatible in a twisted way with the $\Gm$-action $\theta\cdot x_j=\theta^{w_j}x_j$: conjugating by $\theta$ multiplies the time parameter by $\theta^{-s}$. We shall not need this language; all arguments are algebraic.

\subsection{Slopes}
\begin{definition}\label{def:slope}
For $u\in P$ nonzero let $\degt\Phi(u)$ be the degree of $\Phi(u)$ as a polynomial in $t$; it is the largest $\ell$ with $D^\ell u\neq0$. Put $b_j=\degt\Phi(x_j)$ and
\[
 \lambda=\lambda(D)=\max_{1\le j\le n}\frac{b_j}{w_j},\qquad W_D=\max\{w_j:D(x_j)\neq0\}.
\]
We call $b_j/w_j$ the \emph{slope} of $x_j$ and $\lambda$ the slope of $D$.
\end{definition}

\begin{lemma}\label{lem:slope-range}
$b_j\ge1$ if and only if $D(x_j)\neq0$. Moreover
\[
 \frac1{W_D}\le\lambda<\frac1s,\qquad\text{equivalently}\qquad s<\frac1\lambda\le W_D\le W .
\]
If $j$ attains the maximum in the definition of $\lambda$, then $D(x_j)\neq0$ and $w_j-s\in\cS_+$.
\end{lemma}

\begin{proof}
The first statement is the definition of $b_j$. Since $D\neq0$ some $D(x_j)\neq0$, and for such $j$ we have $b_j/w_j\ge1/w_j\ge1/W_D$. So $\lambda\ge1/W_D>0$, and any $j$ attaining $\lambda$ has $b_j\ge1$, hence $D(x_j)\neq0$, hence $w_j\le W_D$. By Lemma~\ref{lem:locnil} applied to $u=x_j$, $\ell=b_j$, we get $b_js<w_j$ for every $j$ with $b_j\ge1$; for $b_j=0$ the inequality $b_js<w_j$ is trivial. Hence $\lambda s<1$. Finally $D(x_j)\in P_{w_j-s}\cap\fm$ is nonzero, so $w_j-s\in\cS_+$.
\end{proof}

\begin{lemma}[Slope bound]\label{lem:slope-bound}
For every nonzero $u\in P_q$,
\[
 \degt\Phi(u)\le\lambda q .
\]
For a monomial, $\degt\Phi(x^c)=\sum_jc_jb_j$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:exp}(1), $\Phi(x^c)=\prod_j\Phi(x_j)^{c_j}$, and since $P[t]$ is a domain the $t$-degree of a product is the sum of the $t$-degrees. Hence $\degt\Phi(x^c)=\sum_jc_jb_j\le\lambda\sum_jc_jw_j=\lambda\wt(x^c)$. A nonzero $u\in P_q$ is a linear combination of monomials of weight $q$, and $\Phi(u)\neq0$ is the corresponding combination of the $\Phi(x^c)$, whose $t$-degrees are at most $\lambda q$.
\end{proof}

\begin{remark}\label{rem:leading}
Let $\Lambda=\{j:b_j=\lambda w_j\}$ and let $\ell_j\in P_{w_j-b_js}$ be the coefficient of $t^{b_j}/b_j!$ in $\Phi(x_j)$, that is $\ell_j=D^{b_j}x_j$. The coefficient of $t^{\lambda q}$ in $\Phi(u)$ for $u\in P_q$ (zero if $\lambda q\notin\ZZ$) is obtained from $u$ by substituting $x_j\mapsto\ell_j/b_j!$ for $j\in\Lambda$ and $x_j\mapsto0$ for $j\notin\Lambda$. Thus equality holds in Lemma~\ref{lem:slope-bound} exactly when this substitution does not kill $u$. We record this because it identifies the generator of defect zero in Proposition~\ref{prop:zerodefect} below in concrete cases, but the proofs do not depend on it.
\end{remark}

\begin{example}\label{ex:CY-exp}
In Example~\ref{ex:CY}, $D=y^{W-1}\pa_x$ gives $\Phi(x)=x+ty^{W-1}$ and $\Phi(y)=y$. So $b_x=1$, $b_y=0$, $\lambda=1/W$ and $W_D=W$. For the generator $f_j=x^{m-1-j}y^{j(W-1)}$ we get $\Phi(f_j)=(x+ty^{W-1})^{m-1-j}y^{j(W-1)}$, of $t$-degree $m-1-j$, while $\lambda\deg f_j=((m-1)W-j)/W$. The slope bound is an equality only for $j=0$, where $\Phi(x^{m-1})$ has $t$-degree $m-1=\lambda(m-1)W$.
\end{example}

\begin{remark}[Characteristic $p$]\label{rem:exp-charp}
In characteristic $p>0$ the series $\exp(tD)$ is not defined in general, because $\ell!=0$ in $k$ for $\ell\ge p$. What survives is a truncated version: for $u\in P_q$ with $q<ps$, Lemma~\ref{lem:locnil} shows that $D^\ell u=0$ unless $\ell<q/s<p$, so the finite sum $\Phi(u)=\sum_{\ell<p}D^\ell u\,t^\ell/\ell!$ makes sense, and the proof of Proposition~\ref{prop:exp}(1) shows $\Phi(uv)=\Phi(u)\Phi(v)$ whenever $u\in P_q$, $v\in P_{q'}$ and $q+q'<ps$. This is the basis of Section~\ref{sec:charp}.
\end{remark}
\section{Defects and descent}\label{sec:descent}

\subsection{Setting}\label{ss:setting}
Throughout this section $\operatorname{char}k=0$, $I\subseteq\fm$ is a homogeneous ideal with $A=P/I$ Artinian, and
\[
 f_1,\dots,f_m\in I
\]
are nonzero weighted homogeneous generators of $I$ of degrees $d_1,\dots,d_m\ge1$ (not necessarily minimal). We fix $s\ge1$ and a nonzero derivation $D$ of $P$ of weight $-s$ with
\[
 D(I)\subseteq I,\qquad D(\fm)\subseteq\fm .
\]
Let $\Phi=\exp(tD)$, $b_j$, $\lambda$ and $W_D$ be as in Section~\ref{sec:exp}. Define
\[
 a_i=\degt\Phi(f_i),\qquad e_i=d_i-\frac{a_i}{\lambda}\qquad(1\le i\le m).
\]
We call $e_i$ the \emph{defect} of $f_i$. By Lemma~\ref{lem:slope-bound}, $a_i\le\lambda d_i$, so
\[
 e_i\ge0\qquad\text{for all }i .
\]
Since $D(I)\subseteq I$, for every $i$ there are weighted homogeneous $h_{ij}\in P_{d_i-s-d_j}$ with
\begin{equation}\label{eq:Df}
 Df_i=\sum_{j=1}^mh_{ij}f_j .
\end{equation}
Indeed $Df_i\in I_{d_i-s}$, and writing $Df_i=\sum_jh_{ij}f_j$ with arbitrary $h_{ij}\in P$, we may replace each $h_{ij}$ by its component of weight $d_i-s-d_j$. We fix such a choice. If $h_{ij}\neq0$ then $d_i-s-d_j\in\cS$; in particular $d_j\le d_i-s<d_i$.

\subsection{A generator of defect zero}
\begin{proposition}[Zero defect]\label{prop:zerodefect}
In the setting of~\S\ref{ss:setting}, $\min_ie_i=0$.
\end{proposition}

\begin{proof}
Choose $j$ with $b_j=\lambda w_j$; by Lemma~\ref{lem:slope-range}, $b_j\ge1$. By Lemma~\ref{lem:artinian} there is $N\ge1$ with $x_j^N\in I$. Write $x_j^N=\sum_ih_if_i$ and replace each $h_i$ by its component of weight $Nw_j-d_i$; the identity persists because $x_j^N$ is homogeneous of weight $Nw_j$. Apply $\Phi$:
\[
 \Phi(x_j)^N=\sum_{i=1}^m\Phi(h_i)\,\Phi(f_i).
\]
The left side has $t$-degree $Nb_j=\lambda Nw_j$, because $P[t]$ is a domain. For each $i$ with $h_i\neq0$, Lemma~\ref{lem:slope-bound} gives
\[
 \degt\big(\Phi(h_i)\Phi(f_i)\big)\le\lambda(Nw_j-d_i)+a_i=\lambda Nw_j-\lambda e_i .
\]
If all $e_i$ were positive, every term on the right would have $t$-degree less than $\lambda Nw_j$, and so would the sum. This contradiction shows that some $e_i$ vanishes.
\end{proof}

\subsection{The descent step}
\begin{proposition}[Descent step]\label{prop:step}
In the setting of~\S\ref{ss:setting}, let $i$ be an index with $a_i\ge1$. Then there is an index $j$ with $h_{ij}\neq0$, hence with $d_i-s-d_j\in\cS$ and $d_j<d_i$, such that
\begin{equation}\label{eq:step}
 a_i-1\le\lambda(d_i-s-d_j)+a_j\qquad\text{and}\qquad e_j\le e_i+\frac1\lambda-s .
\end{equation}
\end{proposition}

\begin{proof}
Apply $\Phi$ to \eqref{eq:Df} and use Proposition~\ref{prop:exp}(3):
\[
 \pa_t\Phi(f_i)=\Phi(Df_i)=\sum_j\Phi(h_{ij})\,\Phi(f_j).
\]
The left side is the $t$-derivative of a polynomial of $t$-degree $a_i\ge1$; its leading coefficient is $a_i$ times a nonzero element of $P$, so it is nonzero in characteristic zero and the left side has $t$-degree exactly $a_i-1$. Hence some term on the right has $t$-degree at least $a_i-1$; in particular its $h_{ij}$ is nonzero. For that $j$, Lemma~\ref{lem:slope-bound} gives
\[
 a_i-1\le\degt\Phi(h_{ij})+\degt\Phi(f_j)\le\lambda(d_i-s-d_j)+a_j .
\]
Dividing by $\lambda$ and rearranging,
\[
 e_j=d_j-\frac{a_j}\lambda\le d_j-\frac{a_i-1}{\lambda}+(d_i-s-d_j)=e_i+\frac1\lambda-s .\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:terminal}
For every $i$, $a_i=0$ if and only if $Df_i=0$.
\end{lemma}

\begin{proof}
$a_i=0$ means $\Phi(f_i)=f_i$, and then $\Phi(Df_i)=\pa_t\Phi(f_i)=0$, so $Df_i=0$ by injectivity of $\Phi$. Conversely $Df_i=0$ gives $\Phi(f_i)=f_i$.
\end{proof}

\subsection{The descent theorem}
For $s\ge1$ define a directed graph $\Gamma_s$ on the index set $\{1,\dots,m\}$ by
\[
 i\to j\quad\Longleftrightarrow\quad d_i-s-d_j\in\cS .
\]
Every edge strictly decreases the degree, so $\Gamma_s$ is acyclic, and any directed path visits generators of pairwise distinct degrees. Let $L_s$ be the largest number of edges in a directed path of $\Gamma_s$. Then
\begin{equation}\label{eq:Ls-tau}
 L_s\le\#\{d_1,\dots,d_m\}-1 .
\end{equation}

\begin{theorem}[Descent theorem]\label{thm:descent}
In the setting of~\S\ref{ss:setting} there are $r\ge1$ and indices $i_0,i_1,\dots,i_r$ such that
\begin{enumerate}
\item $e_{i_0}=0$ and $a_{i_0}\ge1$;
\item $i_{k-1}\to i_k$ is an edge of $\Gamma_s$ for $1\le k\le r$, so $d_{i_0}>d_{i_1}>\dots>d_{i_r}$;
\item $a_{i_k}\ge1$ for $k<r$, and $a_{i_r}=0$, that is $Df_{i_r}=0$;
\item $d_{i_r}=e_{i_r}\le r\big(\tfrac1\lambda-s\big)\le r\,(W_D-s)$.
\end{enumerate}
In particular
\[
 \min_id_i\le d_{i_r}\le L_s\,(W_D-s)\le(\#\{d_1,\dots,d_m\}-1)(W-s).
\]
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:zerodefect} choose $i_0$ with $e_{i_0}=0$. If $a_{i_0}=0$ then $d_{i_0}=e_{i_0}=0$, contradicting $d_{i_0}\ge1$; so $a_{i_0}\ge1$. Inductively, as long as $a_{i_k}\ge1$, Proposition~\ref{prop:step} provides $i_{k+1}$ with $i_k\to i_{k+1}$ in $\Gamma_s$ and $e_{i_{k+1}}\le e_{i_k}+1/\lambda-s$. Because degrees strictly decrease along edges, the process stops after finitely many steps, at an index $i_r$ with $a_{i_r}=0$; then $r\ge1$ and $Df_{i_r}=0$ by Lemma~\ref{lem:terminal}. Summing the inequalities,
\[
 d_{i_r}=e_{i_r}\le e_{i_0}+r\Big(\frac1\lambda-s\Big)=r\Big(\frac1\lambda-s\Big),
\]
and $1/\lambda-s\le W_D-s$ by Lemma~\ref{lem:slope-range}, where $W_D-s>0$. Finally $r\le L_s$ because $i_0\to\dots\to i_r$ is a path in $\Gamma_s$, and $L_s\le\#\{d_i\}-1$ by \eqref{eq:Ls-tau}, while $W_D\le W$.
\end{proof}

\begin{remark}\label{rem:descent-structure}
Several features of the proof deserve comment.
\begin{enumerate}
\item The only place where Artinianness is used is Proposition~\ref{prop:zerodefect}, through the single identity $x_j^N=\sum h_if_i$ for one variable $x_j$ of maximal slope.
\item The only places where characteristic zero is used are Lemma~\ref{lem:noconst} (to arrange $D(\fm)\subseteq\fm$), the existence of $\exp(tD)$, and the nonvanishing of $a_i$ times the leading coefficient in Proposition~\ref{prop:step}. All three survive in characteristic $p$ under a size condition, which is how Section~\ref{sec:charp} proceeds.
\item The descent ends at a generator $f_{i_r}$ annihilated by $D$. Thus every nonzero negative-weight derivation of an Artinian quotient has, for every lift with $D(\fm)\subseteq\fm$ and every homogeneous generating set, a generator of degree at most $L_s(W_D-s)$ that it kills (Corollary~\ref{cor:killed}).
\item The inequality $e_{i_{k+1}}\le e_{i_k}+1/\lambda-s$ only uses that the edge $i_k\to i_{k+1}$ carries a nonzero coefficient. Any additional information on which coefficients $h_{ij}$ can be nonzero, for instance from a known syzygy structure, shortens the possible paths and improves the bound. This is exploited for two variables in Section~\ref{sec:two}.
\end{enumerate}
\end{remark}

\begin{example}\label{ex:descent-CY}
In Example~\ref{ex:CY} with $f_j=x^{m-1-j}y^{j(W-1)}$ ($0\le j\le m-1$) and $D=y^{W-1}\pa_x$, we have $\lambda=1/W$, $a_j=m-1-j$ and
\[
 e_j=(m-1)W-j-W(m-1-j)=j(W-1).
\]
The defect-zero generator is $f_0=x^{m-1}$, and $Df_j=(m-1-j)f_{j+1}$, so the descent is $f_0\to f_1\to\dots\to f_{m-1}$, with $r=m-1$ steps, each raising the defect by exactly $1/\lambda-s=W-1$. It ends at $f_{m-1}=y^{(m-1)(W-1)}$, which $D$ kills, with $d_{m-1}=e_{m-1}=(m-1)(W-1)$. Every inequality in Theorem~\ref{thm:descent} is an equality here.
\end{example}
\section{Proof of the conjecture and its refinements}\label{sec:main}

In this section $\operatorname{char}k=0$. Throughout, $I\subseteq\fm$ is a nonzero homogeneous ideal with $A=P/I$ Artinian. For $s\ge1$ put
\[
 J_s=\{j:w_j-s\in\cS_+\},\qquad W_s=\max\{w_j:j\in J_s\}\quad(J_s\neq\emptyset).
\]
Fix a minimal homogeneous generating set $f_1,\dots,f_\mu$ of $I$, with degrees $d_1,\dots,d_\mu$, and let $\Gamma_s$ and $L_s$ be the graph and its longest path length from Section~\ref{sec:descent}, formed for this generating set. Since $\Gamma_s$ depends only on the degrees, and the multiset of degrees of a minimal generating set is an invariant (Lemma~\ref{lem:nakayama}), so is $L_s=L_s(I)$.

\subsection{The graph criterion}
\begin{theorem}\label{thm:graph}
Let $s\ge1$. If $J_s=\emptyset$, then $\Der_k(A)_{-s}=0$. If $J_s\neq\emptyset$ and
\[
 \alpha(I)>L_s(I)\,(W_s-s),
\]
then $\Der_k(A)_{-s}=0$.
\end{theorem}

\begin{proof}
Let $\delta\in\Der_k(A)_{-s}$ be nonzero. By Corollary~\ref{cor:lift-m} it has a lift $D$ of weight $-s$ with $D(I)\subseteq I$ and $D(\fm)\subseteq\fm$, and $D\neq0$ because $\delta\neq0$. By Lemma~\ref{lem:weights-mod-g}, $D(x_j)=0$ for $j\notin J_s$; so $J_s\neq\emptyset$ and $W_D\le W_s$. Theorem~\ref{thm:descent}, applied to the minimal generating set, gives
\[
 \alpha(I)=\min_id_i\le L_s(I)\,(W_D-s)\le L_s(I)\,(W_s-s),
\]
contrary to the hypothesis.
\end{proof}

Two elementary bounds on $L_s$ turn Theorem~\ref{thm:graph} into statements about the invariants of Section~\ref{sec:prelim}.

\begin{lemma}\label{lem:Ls}
$L_s(I)\le\tau(I)-1$ and $L_s(I)\le\big\lfloor(\beta(I)-\alpha(I))/s\big\rfloor$.
\end{lemma}

\begin{proof}
The first inequality is \eqref{eq:Ls-tau}. For the second, an edge $i\to j$ has $d_i-d_j\ge s$ because $d_i-s-d_j\in\cS\subseteq\ZZ_{\ge0}$. A path with $L$ edges therefore descends from a degree at most $\beta(I)$ to a degree at least $\alpha(I)$ in steps of at least $s$, so $Ls\le\beta(I)-\alpha(I)$.
\end{proof}

\begin{theorem}\label{thm:tau}
Let $s\ge1$.
\begin{enumerate}
\item If $\alpha(I)>(\tau(I)-1)(W-s)$, then $\Der_k(A)_{-s}=0$.
\item If $\alpha(I)>\min\{\tau(I)-1,\lfloor(\beta(I)-\alpha(I))/s\rfloor\}\,(W_s-s)$, then $\Der_k(A)_{-s}=0$.
\item If $\alpha(I)>(\tau(I)-1)(W-g)$, then $\Der_k(A)_{<0}=0$.
\end{enumerate}
\end{theorem}

\begin{proof}
If $J_s=\emptyset$ there is nothing to prove. Otherwise (2) follows from Theorem~\ref{thm:graph} and Lemma~\ref{lem:Ls}, and (1) follows from (2) because $W_s\le W$. For (3), $\Der_k(A)_{-s}=0$ when $s\notin g\ZZ$ by Lemma~\ref{lem:weights-mod-g}, and for $s\in g\ZZ$, $s\ge1$, we have $s\ge g$, so $(\tau-1)(W-s)\le(\tau-1)(W-g)<\alpha(I)$ and (1) applies.
\end{proof}

\subsection{The Chen--Yau conjecture}
\begin{theorem}\label{thm:A}
Let $\operatorname{char}k=0$, let $P$ have positive integer weights with maximum $W$, and let $f_1,\dots,f_m$ be nonzero weighted homogeneous polynomials of degrees $d_1,\dots,d_m\ge1$ such that $A=P/(f_1,\dots,f_m)$ is Artinian. If
\[
 d_i>(m-1)(W-1)\qquad\text{for all }i,
\]
then $A$ has no nonzero derivation of negative weight. In particular Conjecture~\ref{conj:CY} \textup{(}\cite[Conjecture~1.7]{CY}\textup{)} holds.
\end{theorem}

\begin{proof}
Let $I=(f_1,\dots,f_m)$; $I\subseteq\fm$ because all $d_i\ge1$. By \eqref{eq:gen-compare}, $\alpha(I)=\min_id_i$ and $\tau(I)\le\mu(I)\le m$, and $W-g\le W-1$. Hence $\alpha(I)>(m-1)(W-1)\ge(\tau(I)-1)(W-g)$, and Theorem~\ref{thm:tau}(3) applies.
\end{proof}

\begin{remark}\label{rem:A-degenerate}
The hypotheses of Conjecture~\ref{conj:CY} allow some degenerate inputs, which are harmless. If some $f_i$ is zero, it can be deleted, which lowers $m$ and hence the threshold. If some $f_i$ is a nonzero constant (degree $0$), then $A=0$ and there is nothing to prove; in the conjecture this case is excluded anyway as soon as $m\ge2$ and $W\ge2$, since $0\not>(m-1)(W-1)$. The ordering $w_1\ge\dots\ge w_n$ in the conjecture only serves to name $W=w_1$.
\end{remark}

\subsection{The spread criterion}
\begin{theorem}\label{thm:spread}
Let $s\ge1$ with $J_s\neq\emptyset$. If $W_s\alpha(I)>(W_s-s)\beta(I)$, then $\Der_k(A)_{-s}=0$. In particular, if
\[
 W\alpha(I)>(W-g)\beta(I),
\]
then $\Der_k(A)_{<0}=0$.
\end{theorem}

\begin{proof}
The hypothesis is equivalent to $s\alpha>(W_s-s)(\beta-\alpha)$, that is $\alpha>(W_s-s)(\beta-\alpha)/s\ge(W_s-s)\lfloor(\beta-\alpha)/s\rfloor$, and Theorem~\ref{thm:tau}(2) applies. For the second statement let $s\in g\ZZ_{>0}$ with $J_s\neq\emptyset$. Then $s\ge g$ and $W_s\le W$, so $1-s/W_s\le1-g/W$, and $W\alpha>(W-g)\beta$ gives $\alpha>(1-g/W)\beta\ge(1-s/W_s)\beta$, which is the first hypothesis. For $s\notin g\ZZ$ or $J_s=\emptyset$ use Lemma~\ref{lem:weights-mod-g}.
\end{proof}

The spread criterion also has a direct proof that bypasses the descent, which we record because it uses a different piece of information.

\begin{proof}[Second proof of Theorem~\ref{thm:spread}]
Suppose $\delta\neq0$ and let $D$, $\Phi$, $\lambda$ be as before, formed with a minimal generating set. For each $i$ the element $D^{a_i}f_i$ is nonzero, lies in $I$ because $D(I)\subseteq I$, and has weight $d_i-a_is$. Since nonzero elements of $I$ have weight at least $\alpha$, we get $a_i\le(d_i-\alpha)/s$. Let $i_0$ have defect zero (Proposition~\ref{prop:zerodefect}), so $a_{i_0}=\lambda d_{i_0}$. Then
\[
 \frac{1}{W_s}\le\lambda=\frac{a_{i_0}}{d_{i_0}}\le\frac{d_{i_0}-\alpha}{s\,d_{i_0}}\le\frac{\beta-\alpha}{s\beta},
\]
because $d_{i_0}\le\beta$ and $u\mapsto(u-\alpha)/u$ is increasing. Thus $s\beta\le W_s(\beta-\alpha)$, that is $W_s\alpha\le(W_s-s)\beta$.
\end{proof}

\subsection{Corollaries}
\begin{corollary}\label{cor:killed}
Let $\operatorname{char}k=0$ and let $\delta\in\Der_k(A)_{-s}$ be nonzero. For every lift $D$ of $\delta$ with $D(I)\subseteq I$ and $D(\fm)\subseteq\fm$ and every homogeneous generating set of $I$, some generator $f$ satisfies $Df=0$ and $\deg f\le(\tau(I)-1)(W_D-s)$. In particular $D$ annihilates a nonzero element of $I$ of degree at most $(\tau(I)-1)(W-s)$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:descent} to a minimal generating set contained in the given one (Lemma~\ref{lem:nakayama}); the terminal generator $f_{i_r}$ is killed by $D$, and $d_{i_r}\le L_s(W_D-s)\le(\tau-1)(W_D-s)$.
\end{proof}

\begin{corollary}\label{cor:equigenerated}
If all minimal generators of $I$ have the same degree (for instance if $I$ is generated by all monomials of a fixed weight, or by any basis of a subspace of a single $P_d$ generating an $\fm$-primary ideal), then $\Der_k(P/I)_{<0}=0$.
\end{corollary}

\begin{proof}
$\tau(I)=1$, and $\alpha(I)\ge1>0$.
\end{proof}

\begin{corollary}\label{cor:equalweights}
If all weights are equal, then every graded Artinian quotient of $P$ has $\Der_k(A)_{<0}=0$.
\end{corollary}

\begin{proof}
$W=g$, and $\alpha(I)>0=(\tau-1)(W-g)$.
\end{proof}

\begin{corollary}\label{cor:fewdegrees}
Suppose the minimal generators of $I$ have degrees in a set of $t$ values. If $\alpha(I)>(t-1)(W-g)$, then $\Der_k(P/I)_{<0}=0$. This holds regardless of the number of generators.
\end{corollary}

For instance, an ideal with a thousand minimal generators, all of degree $100$ or $101$, in weights at most $50$, has no negative derivations, although Conjecture~\ref{conj:CY} would require degrees above $999\cdot49$.

\subsection{Comparison with earlier bounds}
\begin{proposition}\label{prop:compare-CYZ}
Let $n\ge2$, $w_1\ge w_2\ge\dots\ge w_n$ and $m\ge2$. Then $(m-1)(W-1)<(m-1)(w_1w_2)^{n-1}$. Hence Theorem~\ref{thm:A} strictly contains the large-degree theorem of Chen, Yau and Zuo \cite[Main Theorem~A]{CYZ}, and it holds also for $n=1$.
\end{proposition}

\begin{proof}
$W=w_1\le w_1w_2\le(w_1w_2)^{n-1}$ and $W-1<W$.
\end{proof}

The gap between the two bounds is large. For weights $(5,4,3)$ and $m=4$ relations, \cite{CYZ} requires degrees above $3\cdot20^2=1200$, while Theorem~\ref{thm:A} requires degrees above $12$, and Theorem~\ref{thm:tau}(3) requires $\alpha>(\tau-1)\cdot4$ with $\tau\le4$.

\begin{example}\label{ex:tau-vs-mu}
Let $P=k[x,y,z]$ with weights $(3,2,1)$, so $W=3$, $g=1$. Let $I$ be generated by all monomials of weight $12$ together with all monomials of weight $13$; then $I=\bigoplus_{q\ge12}P_q$. Indeed, let $x^ay^bz^c$ have weight $q\ge14$. If $a\ge4$ it is divisible by $x^4$. If $a\le3$, the divisors $x^ay^{b}z^{c}$ have weights $3a+2b'+c'$, which take every value in $[3a,q]$ if $c\ge1$ and every value of the parity of $3a$ in that interval if $c=0$; one of $12,13$ is such a value. Here $\alpha=12$, $\beta=13$ and $\tau=2$, while $\dim P_{12}=19$, $\dim P_{13}=21$ and $(\fm I)_{13}=zP_{12}$, so $\mu=19+(21-19)=21$. Theorem~\ref{thm:tau}(3) gives vanishing because $12>(2-1)(3-1)$, whereas the bound of Theorem~\ref{thm:A} with $m=\mu=21$ would require $\alpha>40$. Theorem~\ref{thm:spread} also applies: $3\cdot12>2\cdot13$.
\end{example}

\begin{remark}\label{rem:relations-between}
Theorem~\ref{thm:spread} is a consequence of Theorem~\ref{thm:tau}(2), and Theorem~\ref{thm:tau}(3) implies Theorem~\ref{thm:spread} as well: since distinct degrees of minimal generators lie in $g\ZZ\cap[\alpha,\beta]$, we have $\tau-1\le(\beta-\alpha)/g$, and $W\alpha>(W-g)\beta$ is equivalent to $\alpha>(W-g)(\beta-\alpha)/g$. Conversely, Theorem~\ref{thm:spread} is often easier to apply, since it needs only $\alpha$ and $\beta$, which are easy to bound for ideals given by explicit generators. Neither $\tau$ nor $\mu$ need be computed.
\end{remark}

\subsection{The case of complete intersections}
For $\mu(I)=n$ Ma proved that $\Der_k(A)_{<0}=0$ without any degree hypothesis \cite[Main Theorem~A]{MaHalperin}, so for complete intersections Theorems~\ref{thm:A}--\ref{thm:spread} are superseded. They still give a short self-contained proof of vanishing for complete intersections whose relation degrees satisfy $\alpha>(\tau-1)(W-g)$; for example, for complete intersections in which all relations have the same degree, or in which $\min_id_i>(n-1)(W-1)$. In the Jacobian case this recovers the bound of B.~Chen and Yau \cite[Theorem~1.5]{CY} (Corollary~\ref{cor:jacobian}). The genuinely new content of Theorems~\ref{thm:A}--\ref{thm:spread} concerns $\mu(I)>n$, where Example~\ref{ex:CY} shows that a degree hypothesis cannot be avoided.
\section{Optimality}\label{sec:sharp}

In this section $\operatorname{char}k=0$. We show that every bound of Section~\ref{sec:main} is attained, and we determine exactly when Conjecture~\ref{conj:CY} is not vacuous.

\subsection{Staircase families in two variables}
\begin{proposition}\label{prop:staircase-family}
Let $P=k[x,y]$ with weights $\wt(x)=W$ and $\wt(y)=w$, and let $e\ge1$ with $ew<W$. Let $r\ge2$ and let $a_0>a_1>\dots>a_r=0$ be integers. Put
\[
 I=\big(x^{a_k}y^{ke}:0\le k\le r\big),\qquad s=W-ew .
\]
Then:
\begin{enumerate}
\item the $r+1$ displayed monomials form the minimal generating set, their degrees $d_k=a_kW+kew$ are strictly decreasing in $k$, and so $\mu(I)=\tau(I)=r+1$, $\alpha(I)=d_r=rew=r(W-s)$ and $\beta(I)=d_0=a_0W$;
\item $A=P/I$ is Artinian;
\item $D=y^e\pa/\pa x$ has weight $-s$, satisfies $D(I)\subseteq I$, and induces a nonzero element of $\Der_k(A)_{-s}$.
\end{enumerate}
In particular $\alpha(I)=(\tau(I)-1)(W-s)=(\mu(I)-1)(W-s)$ and $\Der_k(A)_{-s}\neq0$, so Theorem~\ref{thm:tau}\textup{(1)} is sharp for this $s$.
\end{proposition}

\begin{proof}
(1) Since the $x$-exponents strictly decrease and the $y$-exponents strictly increase, no monomial in the list divides another, so the list is the minimal monomial generating set. Further $d_k-d_{k+1}=(a_k-a_{k+1})W-ew\ge W-ew>0$. (2) $x^{a_0},y^{re}\in I$. (3) $D$ has weight $ew-W=-s<0$. For $k<r$,
\[
 D\big(x^{a_k}y^{ke}\big)=a_k\,x^{a_k-1}y^{(k+1)e},
\]
which is divisible by $x^{a_{k+1}}y^{(k+1)e}$ because $a_{k+1}\le a_k-1$; for $k=r$ the image is $0$. Hence $D(I)\subseteq I$, since by the Leibniz rule a derivation preserves an ideal as soon as it maps a set of generators into it. Finally $D(x)=y^e$, and $y^e\notin I$: a monomial $y^b$ lies in the monomial ideal $I$ only if some generator divides it, that is only if $b\ge re$, and $re>e$ because $r\ge2$. Hence $\bar D(\bar x)\neq0$.
\end{proof}

With $w=1$, $e=W-1$ and $a_k=r-k$ we recover Example~\ref{ex:CY} (with $m=r+1$). With $w=1$ the proposition gives, for each $s\in\{1,\dots,W-1\}$, the ideal $(x,y^{W-s})^r$ with $\alpha=r(W-s)$ and a derivation of weight $-s$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{c c c c c c}
\toprule
$I$ & $\alpha$ & $\tau$ & $\dim\Der_{-1}$ & $\dim\Der_{-2}$ & $\dim\Der_{-3}$ / $\dim\Der_{-4}$\\
\midrule
$(x,y^4)^2$ & 8 & 3 & 1 & 0 & 0 / 0\\
$(x,y^3)^2$ & 6 & 3 & 1 & 1 & 0 / 0\\
$(x,y^2)^2$ & 4 & 3 & 0 & 1 & 1 / 0\\
$(x,y)^2$ & 2 & 3 & 0 & 0 & 0 / 1\\
$(x,y^3)^3$ & 9 & 4 & 1 & 1 & 0 / 0\\
$(x,y^2)^3$ & 6 & 4 & 1 & 1 & 1 / 0\\
$(x,y)^3$ & 3 & 4 & 0 & 0 & 1 / 1\\
$(x,y)^4$ & 4 & 5 & 0 & 1 & 1 / 1\\
\bottomrule
\end{tabular}
\caption{Negative derivations of $k[x,y]/(x,y^{e})^r$ with $\wt(x)=5$, $\wt(y)=1$. The values agree with Theorem~\ref{thm:two}: $\Der_{-s'}\neq0$ exactly for $s'=5-e'$ with $e\le e'\le re-1$ and $e'\le4$. In each row $\alpha=(\tau-1)(5-s)$ for $s=5-e$, the largest $s$ for which $\Der_{-s}\neq0$; this is the equality case of Theorem~\ref{thm:tau}(1). All entries were also confirmed by the exact computation of Section~\ref{sec:comp}.}
\label{tab:CY5}
\end{table}

\subsection{Padding to any number of variables}
\begin{proposition}\label{prop:padding}
Let $I_0\subseteq k[x,y]$ be as in Proposition~\ref{prop:staircase-family}, with $d_0=\beta(I_0)$. For $n\ge3$ let $P=k[x,y,z_3,\dots,z_n]$ with $\wt(z_j)=1$ and
\[
 I=I_0P+(z_3^{d_0},\dots,z_n^{d_0}).
\]
Then $A=P/I$ is Artinian, $\tau(I)=r+1$, $\mu(I)=r+n-1$, $\alpha(I)=r(W-s)$, the maximal weight is still $W$, and $y^e\pa/\pa x$ induces a nonzero derivation of weight $-s$. Hence Theorem~\ref{thm:tau}\textup{(1)} and \textup{(3)} are sharp in every number $n\ge2$ of variables.
\end{proposition}

\begin{proof}
$A\cong k[x,y]/I_0\otimes_k\bigotimes_jk[z_j]/(z_j^{d_0})$, which is finite-dimensional. The minimal monomial generators are those of $I_0$ and the $z_j^{d_0}$, whose degree $d_0$ already occurs, so $\tau$ is unchanged and $\mu$ grows by $n-2$. The derivation $D=y^e\pa_x$ kills each $z_j^{d_0}$ and preserves $I_0P$, and $y^e\notin I$ because $y^e\notin I_0$ and the tensor decomposition shows $I\cap k[x,y]=I_0$. Since $W\ge2$ and the new weights are $1$, the maximal weight is $W$ and $g=\gcd(W,w,1)=1$.
\end{proof}

\begin{remark}\label{rem:padding-mu}
Adding $n-2$ pure powers preserves $\tau$ but increases $\mu$ by $n-2$. Thus at $s=1$ the padded examples reach $(\mu-n+1)(W-1)$, a deficit of $(n-2)(W-1)$ from the unrestricted maximum. The next argument explains exactly why this deficit is unavoidable for monomial ideals. For arbitrary homogeneous ideals see Question~\ref{q:refined}.
\end{remark}

\subsection{Monomial ideals in a fixed number of variables}
D\'iaz, Liendo, Manzano-Flores and Regeta \cite{DLMR} classify homogeneous locally nilpotent derivations of finite-dimensional monomial algebras using the fine grading. For the role of these derivations in the structure of the automorphism group see also \cite{DLM}. We give the short reduction to a single monomial needed here, then count minimal generators along a divisibility chain.

\begin{theorem}\label{thm:fixedmon}
Let $I$ be a proper monomial ideal with $P/I$ Artinian in characteristic zero. If $\Der_k(P/I)_{-s}\neq0$ for $s>0$, then
\[
 3\le \tau(I),\qquad n+1\le\mu(I),\qquad
 \alpha(I)\le\min\{\tau(I)-1,\mu(I)-n+1\}(W-s).
\]
For each $n\ge2$, $1\le s<W$ and $m\ge n+1$, the largest possible $\alpha(I)$ at $\mu(I)=m$ and maximum weight $W$ in this class is $(m-n+1)(W-s)$.
\end{theorem}

\begin{proof}
Choose a variable $x$ whose image under the derivation is nonzero and choose a monomial $u$ occurring with nonzero coefficient in its standard monomial representative. Then $u\notin I$, and $\wt(u)=\wt(x)-s$ is positive by Corollary~\ref{cor:lift-m}. In particular $x$ does not divide $u$. For every monomial $M\in I$ divisible by $x$ we have
\[
                    (M/x)u\in I.
\]
Indeed, differentiating $M$ produces this term with coefficient equal to the coefficient of $u$ times the exponent of $x$ in $M$. It cannot cancel, since differentiating a different variable leaves at least the original exponent of $x$. The derivative is zero modulo $I$ and membership in a monomial ideal is termwise.

Start at the minimal pure power $M_0=x^a\in I$. As long as $x\mid M_i$, select a minimal generator $M_{i+1}$ dividing $(M_i/x)u$. The exponent of $x$ strictly decreases, so we reach $M_\ell$ independent of $x$. The weights decrease by at least $s$ at each step, giving $\ell+1\le\tau(I)$. The part of $M_i$ coprime to $x$ divides $u^i$ by induction. Hence $M_\ell\mid u^\ell$, so $\ell\ge2$ since $u\notin I$, and
\[
  \alpha(I)\le\wt(M_\ell)\le\ell\,\wt(u)\le\ell(W-s).
\]
Each of $M_1,\ldots,M_{\ell-1}$ contains $x$ but cannot be a pure power, by minimality of $a$. These are distinct mixed generators in addition to the $n$ minimal pure powers required by Artinianness. Thus $\ell-1\le\mu(I)-n$.

For attainment take $r=m-n+1\ge2$, weights $(W,1,\ldots,1)$ and
\[
 I=(x,y^{W-s})^r+(z_3^{rW},\ldots,z_n^{rW}),
\]
omitting the second summand for $n=2$. The first summand has $r+1$ minimal generators of degrees $r(W-s)+is$ for $0\le i\le r$. The extra pure powers have degree $rW$. The derivation $y^{W-s}\pa_x$ preserves $I$ and survives on the quotient since $y^{W-s}\notin I$.
\end{proof}

\subsection{Scaling the weights}
\begin{lemma}\label{lem:scaling}
Let $c\ge1$ and let $P^{(c)}$ be $P$ with weights $cw_1,\dots,cw_n$. A homogeneous ideal $I$ of $P$ is homogeneous in $P^{(c)}$, its invariants become $c\alpha,c\beta,\mu,\tau$, the maximal weight becomes $cW$, the gcd becomes $cg$, and $\Der_k(P^{(c)}/I)_{-cs}=\Der_k(P/I)_{-s}$, while $\Der_k(P^{(c)}/I)_{-s'}=0$ for $c\nmid s'$.
\end{lemma}

\begin{proof}
The homogeneous components are the same, with degrees multiplied by $c$.
\end{proof}

\begin{corollary}\label{cor:scaled-sharp}
For every $g\ge1$, every $W'\ge2$ and every $r\ge2$ there is an Artinian quotient of $k[x,y]$ with weights $(gW',g)$, hence $W=gW'$ and $\gcd=g$, with $\tau=\mu=r+1$, $\alpha=(\tau-1)(W-g)$ and a nonzero derivation of weight $-g$. Thus Theorem~\ref{thm:tau}\textup{(3)} is sharp for every value of $g$ and every multiple $W$ of $g$ with $W\ge2g$.
\end{corollary}

\begin{proof}
Scale Example~\ref{ex:CY} (with $m=r+1$ and $W'$ in place of $W$) by $c=g$: $\alpha=gr(W'-1)=r(W-g)$.
\end{proof}

Note that $W\ge2g$ is automatic when not all weights are equal: some weight is a multiple of $g$ larger than $g$. When all weights are equal there are no negative derivations (Corollary~\ref{cor:equalweights}).

\subsection{The vacuous range}
\begin{theorem}\label{thm:optimal}
Let $\operatorname{char}k=0$ and let $I\subseteq\fm$ be homogeneous with $A=P/I$ Artinian.
\begin{enumerate}
\item If $\mu(I)\le2$, then $\Der_k(A)_{<0}=0$.
\item If all weights are equal, then $\Der_k(A)_{<0}=0$.
\item If $\Der_k(A)_{<0}\neq0$, then $\mu(I)\ge3$, $W\ge2g$ and $\alpha(I)\le(\mu(I)-1)(W-1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Lemma~\ref{lem:basic}(1), $n\le\mu(I)\le2$. If $n=1$ then $I=(x_1^N)$, $\tau(I)=1$, and Corollary~\ref{cor:equigenerated} applies. If $n=2$ and the weights are equal, Corollary~\ref{cor:equalweights} applies. If $n=2$ and the weights differ, then $\tau(I)\le\mu(I)\le2$ and Theorem~\ref{thm:two}(4) below shows $\Der_k(A)_{<0}=0$. (2) is Corollary~\ref{cor:equalweights}. (3) combines (1), (2), the remark after Corollary~\ref{cor:scaled-sharp}, and Theorem~\ref{thm:A}.
\end{proof}

The case $\mu=n=2$ of (1) is also contained in Ma's theorem on complete intersections \cite[Main Theorem~A]{MaHalperin}, and over $\QQ$ in Thomas' theorem on two even generators \cite[Theorem~3]{Thomas} via Meier's equivalence \cite[Theorem~A]{Meier}; the proof given here is self-contained.

\begin{theorem}[Optimality of the Chen--Yau constant]\label{thm:sharp-all}
For integers $m\ge1$ and $W\ge1$ let $c(m,W)$ be the supremum of $\alpha(I)$ over all $n\ge1$, all weight vectors with maximum $W$, and all homogeneous $\fm$-primary $I$ with $\mu(I)=m$ and $\Der_k(P/I)_{<0}\neq0$ \textup{(}with $c(m,W)=-\infty$ if there is no such $I$\textup{)}. Then
\[
 c(m,W)=\begin{cases}(m-1)(W-1)&\text{if }m\ge3\text{ and }W\ge2,\\-\infty&\text{if }m\le2\text{ or }W=1.\end{cases}
\]
Moreover the supremum is attained, already with $n=2$. The same holds if $\mu(I)=m$ is replaced by ``$I$ has a homogeneous generating set of $m$ nonzero elements''. Consequently the constant $(m-1)(w_1-1)$ in Conjecture~\ref{conj:CY} cannot be lowered for any pair $(m,w_1)$ with $m\ge3$, $w_1\ge2$, and for all other pairs the conclusion of the conjecture holds without any degree hypothesis.
\end{theorem}

\begin{proof}
The upper bound $c(m,W)\le(m-1)(W-1)$ is Theorem~\ref{thm:A}. For $m\ge3$ and $W\ge2$, Example~\ref{ex:CY} attains it. If $m\le2$, Theorem~\ref{thm:optimal}(1) shows that no $I$ qualifies; if $W=1$, all weights equal $1$ and Theorem~\ref{thm:optimal}(2) applies. For generating sets of $m$ elements, $\mu(I)\le m$, so the upper bound persists, and the examples have $\mu=m$.
\end{proof}

\begin{proposition}[Sharpness of the spread criterion]\label{prop:spread-sharp}
For every $W\ge2$ and $r\ge2$, the ideal $I=(x,y^{W-1})^r$ in $k[x,y]$ with weights $(W,1)$ satisfies $W\alpha(I)=(W-1)\beta(I)$ and $\Der_k(P/I)_{-1}\neq0$. The ideal $J=(x,y^{W-1})$ itself satisfies $W\alpha(J)=(W-1)\beta(J)$ as well and has $\Der_k(P/J)_{<0}=0$.
\end{proposition}

\begin{proof}
$\alpha(I)=r(W-1)$ and $\beta(I)=rW$; the derivation is that of Example~\ref{ex:CY}. For $J$ we have $\alpha(J)=W-1$, $\beta(J)=W$ and $\mu(J)=2$, so Theorem~\ref{thm:optimal}(1) applies.
\end{proof}

So the boundary case $W\alpha=(W-g)\beta$ of Theorem~\ref{thm:spread} can go either way, and strict inequality cannot be weakened.

\begin{remark}\label{rem:many-s}
The algebras of Proposition~\ref{prop:staircase-family} usually have negative derivations in several weights. For example $(x,y)^4$ with weights $(5,1)$ has $\Der_{-2},\Der_{-3},\Der_{-4}$ all one-dimensional (Table~\ref{tab:CY5}). For $s=4$ this is the equality case $\alpha=4=(\tau-1)(W-s)$; for $s=2,3$ the bound $(\tau-1)(W-s)$ is $12$ and $8$, far from $\alpha$. Thus Theorem~\ref{thm:tau}(1) is sharp for the \emph{largest} weight $s$ of a negative derivation, and the graded bound is not monotone information about the smaller weights. Theorem~\ref{thm:two} below describes the full set of weights.
\end{remark}
\section{Two variables}\label{sec:two}

In two variables the negative derivations of a graded Artinian quotient can be described completely. Throughout this section $\operatorname{char}k=0$, $P=k[x,y]$ with
\[
 \wt(x)=W>w=\wt(y),
\]
and $I\subseteq\fm$ is a homogeneous ideal with $A=P/I$ Artinian. (If the two weights are equal there are no negative derivations, by Corollary~\ref{cor:equalweights}.) Put
\[
 c(I)=\min\{c\ge1:y^c\in I\},\qquad \cE(I)=\{e\ge1:y^e\pa_x(I)\subseteq I\},
\]
where $\pa_x=\pa/\pa x$. Here $c(I)$ exists by Lemma~\ref{lem:artinian}, and $c(I)\in\cE(I)$ because $y^{c(I)}\pa_x$ maps $P$ into $y^{c(I)}P\subseteq I$.

\subsection{The structure theorem}
\begin{theorem}\label{thm:two}
In the setting above:
\begin{enumerate}
\item Every derivation of $A$ of weight $-s<0$ is induced by $\kappa\,y^e\pa_x$ for some $\kappa\in k$, where $e\ge1$ and $ew=W-s$. In particular $\Der_k(A)_{-s}=0$ unless $s<W$ and $w\mid W-s$, and $\dim_k\Der_k(A)_{-s}\le1$.
\item $\cE(I)$ is closed upwards: $e\in\cE(I)$ and $e'\ge e$ imply $e'\in\cE(I)$. Let $e_0(I)=\min\cE(I)$, so $\cE(I)=\{e\ge e_0(I)\}$ and $e_0(I)\le c(I)$.
\item For $s\ge1$ with $ew=W-s$, $e\ge1$, one has $\Der_k(A)_{-s}\neq0$ if and only if $e_0(I)\le e<c(I)$. Hence
\[
 \dim_k\Der_k(A)_{<0}=\#\{e\in\ZZ:e_0(I)\le e<c(I),\ ew<W\},
\]
and $\Der_k(A)_{<0}$ is an abelian Lie algebra.
\item If $\Der_k(A)_{<0}\neq0$ then $\tau(I)\ge3$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $\delta\in\Der_k(A)_{-s}$ and let $D$ be a lift with $D(\fm)\subseteq\fm$ (Corollary~\ref{cor:lift-m}). A monomial $x^ay^b$ of weight $W-s<W$ has $a=0$, so $D(x)\in P_{W-s}\cap\fm$ is a multiple of $y^e$ with $ew=W-s$ and $e\ge1$ (if no such $e$ exists, $D(x)=0$). A monomial of weight $w-s<w$ has $a=0$ (as $W>w$) and then $bw<w$ forces $b=0$; so $D(y)\in P_{w-s}\cap\fm=0$. Thus $D=\kappa y^e\pa_x$. The space of such $D$ is at most one-dimensional, hence so is its image $\Der_k(A)_{-s}$.

(2) If $y^e\pa_x$ preserves $I$, so does $y\cdot y^e\pa_x$ by Lemma~\ref{lem:lift}(3).

(3) By (1) and Lemma~\ref{lem:lift}, $\Der_k(A)_{-s}\neq0$ if and only if $y^e\pa_x$ preserves $I$ and does not map $x$ into $I$, that is, $e\in\cE(I)$ and $y^e\notin I$. The latter means $e<c(I)$, since $y^e\in I$ for all $e\ge c(I)$ and $y^e\notin I$ for $e<c(I)$ by minimality. The dimension count follows from (1)--(2), and the derivations $y^e\pa_x$ commute because $\pa_x(y^{e'})=0$.

(4) Suppose $\Der_k(A)_{-s}\neq0$, induced by $D=y^e\pa_x$ with $e<c(I)$. If $\tau(I)=1$, Corollary~\ref{cor:equigenerated} gives a contradiction. Suppose $\tau(I)=2$, with minimal generator degrees $d_1<d_2$. Let $V_1=I_{d_1}$; it is spanned by the minimal generators of degree $d_1$. Since $D(V_1)\subseteq I_{d_1-s}=0$, every element of $V_1$ is annihilated by $y^e\pa_x$, hence lies in $k[y]$ (characteristic zero). As $V_1\neq0$ and $P_{d_1}\cap k[y]$ is spanned by a single power of $y$, we get $V_1=k\,y^c$ with $cw=d_1$, and then $c=c(I)$. In degrees below $d_2$ the ideal $I$ coincides with $(y^{c})$. Now $A$ is Artinian, so $x^N\in I$ for some $N$, and $I+(y)$ contains $x^N$. Since $(y^c)\subseteq(y)$, some minimal generator $f$ of degree $d_2$ has nonzero image in $P/(y)=k[x]$; as $f$ is homogeneous, $f=\kappa x^{a}+\sum_{a'<a}\kappa_{a'}x^{a'}y^{b_{a'}}$ with $\kappa\neq0$ and $aW=d_2$, so $a\ge1$. Then $Df\in I_{d_2-s}$, and $d_2-s<d_2$ gives $Df\in(y^c)$. The monomials of $Df=\kappa a\,x^{a-1}y^e+\sum_{a'<a}a'\kappa_{a'}x^{a'-1}y^{b_{a'}+e}$ are pairwise distinct, and $(y^c)$ is a monomial ideal, so $\kappa a\,x^{a-1}y^e\in(y^c)$, that is $e\ge c=c(I)$. This contradicts $e<c(I)$.
\end{proof}

\begin{corollary}\label{cor:two-graded}
In two variables with weights $W>w$, the negative derivations of $A$ have weights in the set $\{-(W-ew):e_0(I)\le e<c(I),\ ew<W\}$, an arithmetic progression with difference $w$ \textup{(}possibly empty\textup{)}.
\end{corollary}

\subsection{Monomial ideals}
Every $\fm$-primary monomial ideal of $k[x,y]$ has a unique minimal generating set of the form
\begin{equation}\label{eq:staircase}
 \begin{gathered} x^{a_0},\ x^{a_1}y^{b_1},\ \dots,\ x^{a_{r-1}}y^{b_{r-1}},\ y^{b_r},\\ a_0>a_1>\dots>a_r=0,\quad 0=b_0<b_1<\dots<b_r,\end{gathered}
\end{equation}
the \emph{staircase} of $I$. Define its \emph{gap} $\gap(I)=\max_{0\le k<r}(b_{k+1}-b_k)$, with $\gap(I)=b_0=0$ if $r=0$ (which cannot happen for $\fm$-primary $I$ in two variables, since then $\mu(I)\ge2$).

\begin{proposition}\label{prop:monomial-two}
Let $I$ be an $\fm$-primary monomial ideal with staircase \eqref{eq:staircase}. Then $e_0(I)=\gap(I)$ and $c(I)=b_r$. Consequently:
\begin{enumerate}
\item $\Der_k(A)_{-s}\neq0$ if and only if $s=W-ew$ for an integer $e$ with $\gap(I)\le e<b_r$ and $ew<W$;
\item $\Der_k(A)_{<0}\neq0$ if and only if $\gap(I)<b_r$ and $\gap(I)\,w<W$;
\item $\dim_k\Der_k(A)_{<0}=\max\big\{0,\ \min\{b_r-1,\lfloor(W-1)/w\rfloor\}-\gap(I)+1\big\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
The derivation $y^e\pa_x$ maps monomials to scalar multiples of monomials, so it preserves the monomial ideal $I$ if and only if it maps every minimal generator into $I$. For $k=r$ the image is $0$. For $k<r$ the image of $x^{a_k}y^{b_k}$ is $a_kx^{a_k-1}y^{b_k+e}$ with $a_k\ge1$. A monomial $x^Ay^B$ lies in $I$ if and only if some generator divides it, that is, if and only if $B\ge b_{k'}$ for the least $k'$ with $a_{k'}\le A$. For $A=a_k-1$ that least index is $k+1$. Hence $y^e\pa_x$ preserves $I$ if and only if $b_k+e\ge b_{k+1}$ for all $k<r$, that is $e\ge\gap(I)$. Also $c(I)=b_r$ since $y^b\in I$ iff $b\ge b_r$. Now apply Theorem~\ref{thm:two}(3). For (2), an integer $e$ with $\gap\le e<b_r$ and $ew<W$ exists if and only if $e=\gap$ works. For (3), count the integers $e$ with $\gap\le e\le\min\{b_r-1,\lfloor(W-1)/w\rfloor\}$.
\end{proof}

\begin{proposition}[Equality cases]\label{prop:equality-two}
Let $I$ be an $\fm$-primary monomial ideal with staircase \eqref{eq:staircase}, and suppose $\Der_k(A)_{-s}\neq0$, with $e=(W-s)/w$. Then the degrees $d_k=a_kW+b_kw$ of the minimal generators are strictly decreasing, so $\tau(I)=\mu(I)=r+1$, and
\[
 \alpha(I)\le b_rw\le r\,\gap(I)\,w\le r\,ew=(\tau(I)-1)(W-s).
\]
Equality $\alpha(I)=(\tau(I)-1)(W-s)$ holds if and only if $b_k=ke$ for $0\le k\le r$, in which case $r\ge2$ and $I$ is one of the ideals of Proposition~\ref{prop:staircase-family}. In particular, among monomial ideals in two variables, the equality cases of Theorem~\ref{thm:A} with $W\ge2$ are exactly the ideals $(x^{a_0},x^{a_1}y^e,\dots,y^{re})$ with $ew=W-1$, $r\ge2$ and $a_0>\dots>a_r=0$ arbitrary; for $w=1$ these are the ideals $(x^{a_0},x^{a_1}y^{W-1},\dots,y^{r(W-1)})$, of which the Chen--Yau ideals $(x,y^{W-1})^r$ are the case $a_k=r-k$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:monomial-two}, $\gap(I)\le e$ and $ew<W$. Hence $d_k-d_{k+1}=(a_k-a_{k+1})W-(b_{k+1}-b_k)w\ge W-ew>0$. The generator $y^{b_r}$ has degree $b_rw$, so $\alpha(I)\le b_rw$, and $b_r=\sum_{k<r}(b_{k+1}-b_k)\le r\,\gap(I)\le re$. Equality throughout forces $b_r=re$ with every gap equal to $e$, that is $b_k=ke$. Conversely, if $b_k=ke$ then $r\ge2$ because $e<b_r=re$ (Proposition~\ref{prop:monomial-two}(1)), and Proposition~\ref{prop:staircase-family} gives $\alpha=re w$. For the statement about Theorem~\ref{thm:A}, note that there $\mu=\tau$, so equality $\alpha=(\mu-1)(W-1)$ with a negative derivation means equality in the chain above with $W-s=W-1$, i.e. $s=1$ and $ew=W-1$.
\end{proof}

\subsection{Initial ideals}
For a nonzero homogeneous $u\in P_q$ every monomial of $u$ is determined by its $x$-exponent. Let $\inn(u)$ be the monomial of $u$ with the largest $x$-exponent, and let $\inn(I)$ be the span of all $\inn(u)$, $u\in I$ homogeneous nonzero. This is the initial ideal of $I$ for the monomial order that compares weights first and then $x$-exponents, so $\inn(I)$ is a monomial ideal and
\begin{equation}\label{eq:hilb}
 \dim_k\inn(I)_q=\dim_kI_q\qquad\text{for all }q
\end{equation}
(see \cite[Theorem~15.26]{Eisenbud}; in the present graded situation it is just Gaussian elimination in each $P_q$, ordering monomials by $x$-exponent). In particular $P/\inn(I)$ is Artinian and $\alpha(\inn(I))=\alpha(I)$.

\begin{proposition}\label{prop:initial}
$\cE(I)\subseteq\cE(\inn(I))$ and $c(\inn(I))=c(I)$. Consequently $\dim_k\Der_k(P/I)_{-s}\le\dim_k\Der_k(P/\inn(I))_{-s}$ for every $s\ge1$, and $e_0(I)\ge\gap(\inn(I))$.
\end{proposition}

\begin{proof}
Let $e\in\cE(I)$ and let $x^ay^b=\inn(u)$ with $u\in I_q$, say $u=\kappa x^ay^b+(\text{terms with smaller }x\text{-exponent})$ and $\kappa\neq0$. If $a=0$, then $y^e\pa_x(x^ay^b)=0$. If $a\ge1$, then
\[
 y^e\pa_xu=\kappa a\,x^{a-1}y^{b+e}+(\text{terms with }x\text{-exponent}<a-1),
\]
and $\kappa a\neq0$, so $\inn(y^e\pa_xu)=x^{a-1}y^{b+e}$, which lies in $\inn(I)$ because $y^e\pa_xu\in I$. Thus $y^e\pa_x$ maps every monomial of $\inn(I)$ into $\inn(I)$, hence preserves it. For the second statement, $y^c\in\inn(I)$ iff some $u\in I_{cw}$ has $\inn(u)=y^c$; a homogeneous $u$ with $\inn(u)=y^c$ has no term involving $x$, so $u=\kappa y^c$. Hence $y^c\in\inn(I)\iff y^c\in I$. The remaining statements follow from Theorem~\ref{thm:two}(3) and Proposition~\ref{prop:monomial-two}.
\end{proof}

\begin{corollary}\label{cor:two-gap}
If $A=k[x,y]/I$ has a derivation of weight $-s<0$, with $ew=W-s$, then the staircase $(a_k,b_k)_{0\le k\le r}$ of $\inn(I)$ has all gaps at most $e$, $b_r=c(I)>e$, and
\[
 \alpha(I)\le c(I)\,w\le r\,e\,w=(\mu(\inn(I))-1)(W-s).
\]
\end{corollary}

\begin{proof}
Combine Propositions~\ref{prop:initial}, \ref{prop:monomial-two} and~\ref{prop:equality-two} for $\inn(I)$, and $\alpha(\inn(I))=\alpha(I)$.
\end{proof}

\begin{remark}\label{rem:two-weaker}
Corollary~\ref{cor:two-gap} gives a second proof of Theorem~\ref{thm:A} in two variables in the special form $\alpha\le c(I)w$, with the additional information that the pure power $y^{c(I)}$ has degree at least $\alpha$ and at most $r(W-s)$. Since $\mu(\inn(I))\ge\mu(I)$ in general, it does not by itself give the bound in terms of $\mu(I)$; that is supplied by Theorem~\ref{thm:tau}.
\end{remark}

\begin{remark}[Invariance]\label{rem:two-invariance}
The graded automorphisms of $k[x,y]$ with weights $W>w$ are $x\mapsto\kappa x+\rho y^{W/w}$, $y\mapsto\kappa'y$ with $\kappa,\kappa'\in k^\times$, where $\rho=0$ unless $w\mid W$: a weighted homogeneous polynomial of weight $w$ is a multiple of $y$, and one of weight $W$ is a combination of $x$ and $y^{W/w}$. If $\varphi$ is such an automorphism, then $\varphi(y^e\pa_x)\varphi^{-1}=(\kappa'^{\,e}/\kappa)\,y^e\pa_x$, as one checks on $\varphi(x)$ and $\varphi(y)$. Hence $\cE(\varphi(I))=\cE(I)$ and $c(\varphi(I))=c(I)$: these are invariants of the graded isomorphism class of $A$. The ideal $\inn(I)$, on the other hand, depends on coordinates. For example the image of $(x^2,xy^3,y^6)$ under $x\mapsto x+y^4$ (weights $(4,1)$) is again $(x^2,xy^3,y^6)$, because $xy^4$, $y^7$ and $y^8$ already lie in the ideal.
\end{remark}

\begin{question}\label{q:two-normal-form}
Let $I\subseteq k[x,y]$ be homogeneous and $\fm$-primary with $\Der_k(P/I)_{<0}\neq0$. Is $I$ always the image of a monomial ideal under a graded automorphism? If so, Proposition~\ref{prop:equality-two} would classify all equality cases of Theorem~\ref{thm:A} in two variables.
\end{question}
\section{Positive characteristic}\label{sec:charp}

In this section $\operatorname{char}k=p>0$. Conjecture~\ref{conj:CY} is stated in characteristic zero, and for good reason: we show that no degree threshold at all suffices in characteristic $p$, and then that the descent of Section~\ref{sec:descent} still works when $p$ is large compared with the socle degree.

\subsection{Failure of every threshold}
\begin{theorem}\label{thm:charp-counter}
Let $\operatorname{char}k=p>0$, $n\ge2$, $m\ge n$ and $B\ge0$. For any weights $w_1,\dots,w_n$ there is an $\fm$-primary monomial ideal $I\subseteq k[x_1,\dots,x_n]$ with $\mu(I)=m$, $\alpha(I)>B$ and $\Der_k(P/I)_{-w_1}\neq0$. For $n=1$ the same holds with $m=1$.
\end{theorem}

\begin{proof}
Choose $e$ with $p^e>B$ and put $q=p^e$. Let $X$ be a variable of weight $qw_1$ and $Q=k[X,x_2,\dots,x_n]$. Choose an $\fm_Q$-primary monomial ideal $I_0\subseteq Q$ with $\mu(I_0)=m$ and $\alpha(I_0)>B$; for instance, for $n\ge2$ take $N$ large and
\[
 I_0=(X^{N-i}x_2^{iN}:0\le i\le m-n)+(x_2^{(m-n+1)N},x_3^N,\dots,x_n^N)
\]
(with $N\ge m$), whose $m$ listed monomials are pairwise non-divisible and whose degrees exceed $B$ once $N\min_jw_j>B$. Let $\varphi\colon Q\to P$ be the injective $k$-algebra map with $\varphi(X)=x_1^{q}$ and $\varphi(x_j)=x_j$; it preserves weights. Let $I=\varphi(I_0)P$. Since $\varphi$ maps monomials to monomials and $x^c\mid x^{c'}$ in $Q$ if and only if $\varphi(x^c)\mid\varphi(x^{c'})$ in $P$, the images of the minimal generators of $I_0$ are the minimal generators of $I$, so $\mu(I)=m$, $\alpha(I)=\alpha(I_0)>B$, and $I$ is $\fm$-primary because it contains a power of each variable.

Let $D=\pa/\pa x_1$, of weight $-w_1$. Every generator of $I$ has the form $x_1^{qc_1}u$ with $u$ free of $x_1$, and $D(x_1^{qc_1}u)=qc_1x_1^{qc_1-1}u=0$ because $p\mid q$. So $D(I)\subseteq I$. But $D(x_1)=1\notin I$, so $D$ induces a nonzero derivation of weight $-w_1$. For $n=1$ take $I=(x_1^{q})$.
\end{proof}

\begin{remark}\label{rem:charp-counter}
In the examples of Theorem~\ref{thm:charp-counter} the class of $x_1^{q-1}$ is nonzero in $A$, so $\sigma(A)+W\ge q\ge p$, in accordance with Theorem~\ref{thm:charp} below. The simplest instance is $k[x]/(x^p)$ with the derivation $\pa/\pa x$, noted already in \cite[Remark~1.2]{CLYZ} and \cite{MaHalperin}. Ma also gives \cite[Example after Main Theorem~B]{MaHalperin} a complete intersection $k[x,y]/(xy^p,y^{p+1}+x^{2p+2})$ with weights $(1,2)$, of dimension $(2p+1)(p+1)\not\equiv0\pmod p$, that has a derivation of weight $-1$; there the relation degrees are $2p+1$ and $2p+2$.
\end{remark}

\subsection{The truncated exponential}
Let $D$ be a derivation of $P$ of weight $-s$, $s\ge1$, with $D(\fm)\subseteq\fm$. Lemma~\ref{lem:locnil} holds in any characteristic: for $u\in P_q$ with $q\ge1$, $D^\ell u\neq0$ implies $\ell s<q$. Let
\[
 P_{<ps}=\bigoplus_{q<ps}P_q,
\]
and for $u\in P_{<ps}$ define
\[
 \Phi(u)=\sum_{\ell=0}^{p-1}\frac{D^\ell u}{\ell!}\,t^\ell\in P[t].
\]
For $u\in P_q$ with $q<ps$, every $\ell$ with $D^\ell u\neq0$ satisfies $\ell<q/s<p$, so no term is lost by the truncation, and the coefficients $1/\ell!$ make sense.

\begin{proposition}\label{prop:trunc}
\begin{enumerate}
\item If $u\in P_q$, $v\in P_{q'}$ and $q+q'<ps$, then $\Phi(uv)=\Phi(u)\Phi(v)$.
\item $\Phi(u)|_{t=0}=u$, so $\Phi$ is injective on $P_{<ps}$.
\item $\pa_t\Phi(u)=\Phi(Du)$ for $u\in P_{<ps}$.
\item If $J$ is an ideal with $D(J)\subseteq J$, then $\Phi(J\cap P_{<ps})\subseteq J[t]$.
\item With $b_j=\degt\Phi(x_j)$ for $w_j<ps$ and $\lambda=\max_jb_j/w_j$ \textup{(}the maximum over $j$ with $w_j<ps$\textup{)}, one has $\degt\Phi(u)\le\lambda q$ for nonzero $u\in P_q$, $q<ps$, and $\lambda s<1$; if $D\neq0$ and $W<ps$ then $\lambda\ge1/W_D$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $q+q'<ps$, all $\ell$ that occur in $D^\ell(uv)$, $D^au$, $D^bv$ are less than $p$, and the identity $D^\ell(uv)/\ell!=\sum_{a+b=\ell}(D^au/a!)(D^bv/b!)$ holds for $\ell<p$ as in Proposition~\ref{prop:exp}. Comparing coefficients gives the claim. (2)--(4) are as in Proposition~\ref{prop:exp}; for (3) note that $Du$ again lies in $P_{<ps}$. (5) By (1) and induction, $\Phi(x^c)=\prod_j\Phi(x_j)^{c_j}$ for monomials of weight $<ps$, because all partial products have weight $<ps$. The rest is the proof of Lemmas~\ref{lem:slope-range} and~\ref{lem:slope-bound}.
\end{proof}

\subsection{A positive result}
\begin{theorem}\label{thm:charp}
Let $\operatorname{char}k=p>0$, let $I\subseteq\fm$ be homogeneous with $A=P/I$ Artinian and nonzero, and assume
\[
 p>\sigma(A)+W .
\]
Then for every $s\ge1$, $\Der_k(A)_{-s}=0$ whenever $\alpha(I)>L_s(I)(W_s-s)$; in particular whenever $\alpha(I)>(\tau(I)-1)(W-s)$. Consequently $\Der_k(A)_{<0}=0$ whenever $\alpha(I)>(\tau(I)-1)(W-g)$, and Theorems~\ref{thm:A} and~\ref{thm:spread} hold verbatim under the assumption $p>\sigma(A)+W$.
\end{theorem}

\begin{proof}
We go through the proof of Theorem~\ref{thm:graph} and check that every polynomial to which $\Phi$ is applied has weight less than $ps$, and that every integer by which we divide or whose nonvanishing we use is less than $p$. Note $ps\ge p>\sigma(A)+W$.

Let $\delta\in\Der_k(A)_{-s}$ be nonzero. Since $p>\sigma(A)+1$, Corollary~\ref{cor:lift-m} provides a lift $D\neq0$ with $D(I)\subseteq I$ and $D(\fm)\subseteq\fm$, and $D(x_j)=0$ for $j\notin J_s$. Let $f_1,\dots,f_\mu$ be a minimal generating set; by Lemma~\ref{lem:basic}(2) its degrees satisfy $d_i\le\beta(I)\le\sigma(A)+W<ps$. Also all $w_j\le W<ps$. So $\Phi(f_i)$, $a_i=\degt\Phi(f_i)$, $b_j$, $\lambda$ and the defects $e_i=d_i-a_i/\lambda\ge0$ are defined, by Proposition~\ref{prop:trunc}(5).

\emph{Zero defect.} Choose $j$ with $b_j=\lambda w_j$, so $b_j\ge1$. Let $N$ be minimal with $Nw_j>\sigma(A)$; then $x_j^N\in I$ and $Nw_j\le\sigma(A)+w_j<ps$. Write $x_j^N=\sum_ih_if_i$ with $h_i\in P_{Nw_j-d_i}$. All products $h_if_i$ have weight $Nw_j<ps$, so Proposition~\ref{prop:trunc}(1) gives $\Phi(x_j)^N=\sum_i\Phi(h_i)\Phi(f_i)$, and the argument of Proposition~\ref{prop:zerodefect} shows that some $e_{i}$ vanishes.

\emph{Descent step.} For $a_i\ge1$ write $Df_i=\sum_jh_{ij}f_j$ with $h_{ij}\in P_{d_i-s-d_j}$; all products have weight $d_i-s<ps$, so $\pa_t\Phi(f_i)=\Phi(Df_i)=\sum_j\Phi(h_{ij})\Phi(f_j)$. The leading coefficient of $\pa_t\Phi(f_i)$ is $a_i$ times the nonzero leading coefficient of $\Phi(f_i)$, and $1\le a_i\le\lambda d_i<d_i/s\le d_i<p$, so it is nonzero. The rest of Proposition~\ref{prop:step} and of Theorem~\ref{thm:descent} is unchanged, including Lemma~\ref{lem:terminal}, since $\Phi$ is injective on $P_{<ps}$.

This yields $\alpha(I)\le L_s(I)(W_D-s)\le L_s(I)(W_s-s)$, a contradiction. The remaining statements follow exactly as Theorem~\ref{thm:tau}, Theorem~\ref{thm:A} and Theorem~\ref{thm:spread} follow from Theorem~\ref{thm:graph}.
\end{proof}

\begin{corollary}\label{cor:charp-sharp}
The hypothesis $p>\sigma(A)+W$ in Theorem~\ref{thm:charp} cannot be replaced by $p\ge\sigma(A)+W$.
\end{corollary}

\begin{proof}
For $A=k[x]/(x^p)$ with $\wt(x)=1$ we have $\sigma(A)=p-1$, $W=1$, $\sigma(A)+W=p$, $\tau=1$, and the degree hypothesis $\alpha=p>0$ holds; yet $\pa/\pa x$ is a nonzero derivation of weight $-1$.
\end{proof}

\begin{remark}\label{rem:charp-compare}
For complete intersections Ma proved vanishing under $p>\dim_kA$ \cite[Main Theorem~B]{MaHalperin}, with no degree hypothesis. Theorem~\ref{thm:charp} applies to all Artinian quotients but needs the degree hypothesis. The two size conditions are not comparable in general: $\sigma(A)+W$ can be much smaller than $\dim_kA$ (for instance when $n$ is large), and it can be larger (when many $A_q$ vanish because the weights are large). For $k[x]/(x^p)$ both conditions fail by exactly one.
\end{remark}

\begin{example}\label{ex:charp-CY}
The Chen--Yau algebras $A=k[x,y]/(x,y^{W-1})^{r}$ with weights $(W,1)$ have $\sigma(A)=rW-2$ (the socle is spanned by the monomials $x^{r-1-j}y^{j(W-1)+W-2}$, $0\le j\le r-1$, of degrees $rW-2-j$). In every characteristic the derivation $D=y^{W-1}\pa_x$ preserves $I$, because $D(x^{r-j}y^{j(W-1)})=(r-j)\,x^{r-1-j}y^{(j+1)(W-1)}$ is a multiple (possibly zero) of the next generator, and $D(x)=y^{W-1}\notin I$. Thus these algebras have a negative derivation in every characteristic, consistently with the fact that they violate the degree hypothesis.
\end{example}
\section{Applications to algebras from singularity theory and to operations on ideals}\label{sec:apps}

Throughout this section $\operatorname{char}k=0$ and $w_{\min}=\min_jw_j$.

\subsection{Jacobian and moduli algebras}
Let $f\in P_d$ and let $J(f)=(\pa f/\pa x_1,\dots,\pa f/\pa x_n)$. If $P/J(f)$ is Artinian, then every $\pa f/\pa x_j$ is nonzero (otherwise $J(f)$ would be generated by polynomials not involving the variable $x_j$, and no power of $x_j$ could lie in $J(f)$), so $\pa f/\pa x_j$ is a nonzero homogeneous generator of degree $d-w_j$, and $d>W$. By the weighted Euler identity $d\cdot f=\sum_jw_jx_j\pa f/\pa x_j$, the moduli algebra $P/(f,J(f))$ equals $P/J(f)$.

\begin{corollary}\label{cor:jacobian}
Let $f\in P_d$ with $A=P/J(f)$ Artinian, and let $t$ be the number of distinct weights. If
\[
 d-W>\min\Big\{t-1,\Big\lfloor\frac{W-w_{\min}}{g}\Big\rfloor\Big\}\,(W-g),
\]
then $\Der_k(A)_{<0}=0$. In particular this holds if $g\,d>W^2-(W-g)w_{\min}$, and hence if $d>W^2-W+1$.
\end{corollary}

\begin{proof}
The partial derivatives generate $J(f)$ in degrees $d-w_j$, so by \eqref{eq:gen-compare} $\alpha=d-W$, $\beta\le d-w_{\min}$, and $\tau\le t$. Moreover the distinct generator degrees lie in $g\ZZ\cap[d-W,d-w_{\min}]$, so $\tau-1\le(W-w_{\min})/g$. Theorem~\ref{thm:tau}(3) gives the first statement. The condition $g(d-W)>(W-w_{\min})(W-g)$ is equivalent to $gd>W^2-(W-g)w_{\min}$. Finally, if $d>W^2-W+1$: for $g=1$ we have $W^2-(W-1)w_{\min}\le W^2-W+1<d$; for $g\ge2$ we have $gd>2(W^2-W+1)\ge W^2\ge W^2-(W-g)w_{\min}$.
\end{proof}

The bound $d>W^2-W+1$ is exactly the hypothesis of B.~Chen and Yau \cite[Theorem~1.5]{CY}. Corollary~\ref{cor:jacobian} improves it when the weights take few values or when $w_{\min}$ is large; for instance for weights $(W,W-1,\dots,W-1)$ it only needs $d>2W-1$. Of course, Yau's conjecture is now known without any degree hypothesis \cite[Theorem~1.1]{CLYZ}, \cite{MaYau}; we include Corollary~\ref{cor:jacobian} to show that the descent of Section~\ref{sec:descent}, which ignores the gradient structure completely, already recovers the earlier large-degree theorem.

\subsection{$k$-th Tjurina algebras}
For $f\in P_d$ with $P/J(f)$ Artinian and $k\ge0$ (we write $\kappa$ for this integer to avoid a clash with the field) consider
\[
 A_\kappa(f)=P/\big(f,\fm^\kappa J(f)\big),
\]
the $\kappa$-th Tjurina algebra of the weighted homogeneous singularity $f=0$ in the sense of Hu, Yau and Zuo \cite{HuYauZuo}; in \cite{HYZkth} Hussain, Yau and Zuo study its derivation algebra, the $\kappa$-th Yau algebra. Here $\fm^\kappa$ is the $\kappa$-th power of the maximal ideal in the ordinary sense. For $\kappa\le1$, $f\in\fm J(f)\subseteq\fm^\kappa J(f)$ by the Euler identity, but for $\kappa\ge2$ the generator $f$ is in general needed. The ideal $(f,\fm^\kappa J(f))$ is homogeneous and contains the $\fm$-primary ideal $\fm^\kappa J(f)$, so $A_\kappa(f)$ is a graded Artinian algebra.

\begin{corollary}\label{cor:tjurina}
Let $f\in P_d$ with $P/J(f)$ Artinian and let $\kappa\ge0$. If
\[
 g\,d>W\max\{0,\,W-\kappa w_{\min}\}+(W-g)(\kappa W-w_{\min}),
\]
then $A_\kappa(f)$ has no nonzero negative-weight derivation.
\end{corollary}

\begin{proof}
The ideal is generated by $f$ and the products $x^c\,\pa f/\pa x_j$ with $\sum_jc_j=\kappa$, which are homogeneous of degree $d-w_j+\wt(x^c)\in[d-W+\kappa w_{\min},\,d-w_{\min}+\kappa W]$. Discarding zero products, \eqref{eq:gen-compare} gives
\[
 \alpha\ge\min\{d,\,d-W+\kappa w_{\min}\},\qquad \beta\le\max\{d,\,d-w_{\min}+\kappa W\}.
\]
For $\kappa\ge1$ the maximum is $d-w_{\min}+\kappa W$; for $\kappa=0$ the generator $f$ is redundant and $\beta\le d-w_{\min}$. So in all cases $\beta\le d+\kappa W-w_{\min}$. If $\kappa w_{\min}\le W$, the criterion $W\alpha>(W-g)\beta$ of Theorem~\ref{thm:spread} is implied by
\[
 W(d-W+\kappa w_{\min})>(W-g)(d-w_{\min}+\kappa W),
\]
which rearranges to $gd>W(W-\kappa w_{\min})+(W-g)(\kappa W-w_{\min})$. If $\kappa w_{\min}>W$, then $\alpha\ge d$ and the criterion is implied by $Wd>(W-g)(d-w_{\min}+\kappa W)$, i.e. $gd>(W-g)(\kappa W-w_{\min})$. Both cases are covered by the displayed hypothesis.
\end{proof}

\begin{example}\label{ex:tjurina}
Let $P=k[x,y]$ with weights $(2,1)$ and $f=x^a+y^{2a}$, $d=2a$, $a\ge2$; then $J(f)=(x^{a-1},y^{2a-1})$ is $\fm$-primary. Here $W=2$, $w_{\min}=g=1$. Corollary~\ref{cor:tjurina} gives vanishing for $A_1(f)$ when $2a>2\cdot1+1\cdot1=3$, i.e. for all $a\ge2$; for $A_2(f)$ when $2a>0+3$, i.e. $a\ge2$; and for $A_\kappa(f)$ in general when $2a>2\kappa-1$, i.e. $\kappa\le a$. For larger $\kappa$ the criterion does not apply as stated, but Theorem~\ref{thm:tau}(3) may still, since it only counts distinct degrees.
\end{example}

We have not found statements about negative-weight derivations of $A_\kappa(f)$ for $\kappa\ge1$ in \cite{HYZkth,HuYauZuo}; the conjectures there concern the dimensions of these algebras and of their derivation algebras. Related vanishing statements are known for other algebras attached to singularities: for the new moduli algebras $P/(f,J(f),\det\operatorname{Hess}f)$ by Liu, Yau and Zuo \cite{LYZ} (conjectured and proved in low dimension by Ma, Yau and Zuo \cite{MYZnew}), for $k$-th Hessian algebras in small dimensions by Ma, Yau and Zuo \cite{MYZhess}, and for higher Nash blowup local algebras by Badilla-C\'espedes, Castorena, Duarte and N\'u\~nez-Betancourt \cite{BCDN}, answering a conjecture of Hussain, Ma, Yau and Zuo \cite{HMYZ} (with an earlier partial answer in \cite{BCD}). Those algebras are not given by explicit degree data of the kind used here, and the results quoted are proved by different methods.

\subsection{Powers and products of ideals}
\begin{corollary}\label{cor:powers}
Let $I_1,\dots,I_r\subseteq\fm$ be homogeneous $\fm$-primary ideals with $W\alpha(I_i)>(W-g)\beta(I_i)$ for all $i$. Then for all exponents $q_1,\dots,q_r\ge0$, not all zero, the algebra $P/I_1^{q_1}\cdots I_r^{q_r}$ has no nonzero negative-weight derivation.
\end{corollary}

\begin{proof}
Let $I=\prod_iI_i^{q_i}$. Products of minimal generators generate $I$, so $\alpha(I)=\sum_iq_i\alpha(I_i)$ and $\beta(I)\le\sum_iq_i\beta(I_i)$. Summing the hypotheses with weights $q_i$ gives $W\alpha(I)>(W-g)\beta(I)$, and Theorem~\ref{thm:spread} applies. (The equality $\alpha(I)=\sum q_i\alpha(I_i)$ holds because $P$ is a domain: the product of the lowest-degree components is nonzero.)
\end{proof}

\begin{remark}\label{rem:powers-boundary}
The Chen--Yau ideals are powers $J^r$ of $J=(x,y^{W-1})$, and $J$ lies exactly on the boundary $W\alpha(J)=(W-1)\beta(J)$. So Corollary~\ref{cor:powers} is sharp: the strict inequality for the base ideals cannot be relaxed, even though $P/J$ itself has no negative derivations (Proposition~\ref{prop:spread-sharp}). Note also that $\tau(J^r)-1\le r(\beta(J)-\alpha(J))/g$ grows linearly in $r$, as does $\alpha(J^r)$; so $\alpha(J^r)/(\tau(J^r)-1)\ge g\alpha(J)/(\beta(J)-\alpha(J))$ for all $r$. Since $W\alpha-(W-g)\beta=g\alpha-(W-g)(\beta-\alpha)$, Theorem~\ref{thm:tau}(3), applied to all powers of $J$ through this lower bound, yields exactly the spread criterion for $J$.
\end{remark}

\begin{corollary}\label{cor:tensor}
Let $A'=k[x]/I'$ and $A''=k[z]/I''$ be graded Artinian quotients of weighted polynomial rings in disjoint sets of variables, and $A=A'\otimes_kA''$. Then $\Der_k(A)_{<0}=0$ if and only if $\Der_k(A')_{<0}=0$ and $\Der_k(A'')_{<0}=0$.
\end{corollary}

\begin{proof}
A derivation $\delta$ of $A$ is the sum of the derivation that agrees with $\delta$ on $A'\otimes1$ and kills $1\otimes A''$ and the one with the roles exchanged, because a derivation of $A$ is determined by its values on the generators $x_j\otimes1$ and $1\otimes z_l$ and these values can be prescribed independently. The first kind is a derivation $A'\to A'\otimes A''$, and choosing a homogeneous basis of the finite-dimensional space $A''$ identifies these with $\Der_k(A')\otimes A''$; similarly for the second kind. Hence $\Der_k(A)=\Der_k(A')\otimes A''\oplus A'\otimes\Der_k(A'')$, compatibly with weights. Since $A'$ and $A''$ are nonnegatively graded, an element $\delta\otimes a''$ with $\delta$ of weight $q$ and $a''\in A''_{q''}$ has weight $q+q''$. If both factors have no negative derivations, all weights are nonnegative. Conversely, a negative derivation $\delta$ of $A'$ gives the negative derivation $\delta\otimes1$ of $A$.
\end{proof}

Corollary~\ref{cor:tensor} illustrates a weakness of the threshold in Conjecture~\ref{conj:CY}: for $A'\otimes A''$ the number of relations is $\mu(I')+\mu(I'')$, so the threshold grows, while the truth is inherited from the factors. The invariant $\tau$ behaves better: if $I'$ and $I''$ have the same set of generator degrees, then $\tau(I'+I'')=\tau(I')$.

\subsection{Lie-theoretic consequences}
\begin{corollary}\label{cor:lie}
Suppose $\Der_k(A)_{<0}=0$, for instance under any of the hypotheses of Theorems~\ref{thm:A}--\ref{thm:spread}. Then $\mathfrak n=\bigoplus_{q>0}\Der_k(A)_q$ is a nilpotent ideal of the Lie algebra $\Der_k(A)$, and
\[
 \Der_k(A)=\Der_k(A)_0\ltimes\mathfrak n .
\]
In particular $\Der_k(A)$ is solvable if and only if $\Der_k(A)_0$ is, and the semisimple part of $\Der_k(A)$ \textup{(}the quotient by its solvable radical\textup{)} equals that of $\Der_k(A)_0$, the Lie algebra of the group of graded automorphisms of $A$.
\end{corollary}

\begin{proof}
$[\Der_q,\Der_{q'}]\subseteq\Der_{q+q'}$. Since there are no negative weights, $\mathfrak n$ is an ideal, $\Der_k(A)_0$ is a complementary subalgebra, and $\mathfrak n$ is nilpotent because $\Der_k(A)_q=0$ for $q>\sigma(A)$: a derivation of weight $q>\sigma(A)$ maps each $\bar x_j$ into $A_{w_j+q}=0$. The radical of $\Der_k(A)$ is the preimage of the radical of $\Der_k(A)_0\cong\Der_k(A)/\mathfrak n$.
\end{proof}

Questions of solvability of derivation algebras of Artinian algebras go back to Yau's work on Lie algebras of isolated singularities \cite{Yau83,Yau91} and were studied by Schulze \cite{Schulze} and in \cite{LYZ}; Corollary~\ref{cor:lie} reduces them, under our hypotheses, to the algebra $\Der_k(A)_0$ of grading-preserving derivations.
\section{Derivations of nonnegative weight}\label{sec:nonneg}

The vanishing theorems concern the negative part of $\Der_k(A)$. In this section we record what can be said about the rest, both because it is used in the computations of Section~\ref{sec:comp} and because, once negative weights are excluded, the nonnegative part carries all of the structure. Throughout, $A=P/I$ with $I=(f_1,\dots,f_m)$ minimally generated by homogeneous $f_i$ of degrees $d_i$, and $I\subseteq\fm$.

\subsection{The Jacobian description}
For $q\in\ZZ$ consider the $k$-linear map
\[
 \mathcal J_q\colon\bigoplus_{j=1}^nA_{w_j+q}\longrightarrow\bigoplus_{i=1}^mA_{d_i+q},\qquad (a_j)_j\longmapsto\Big(\sum_{j}\overline{\frac{\pa f_i}{\pa x_j}}\,a_j\Big)_i ,
\]
where $A_t=0$ for $t<0$.

\begin{proposition}\label{prop:jacobian-map}
For every $q\in\ZZ$ and every field $k$, the map $\delta\mapsto(\delta(\bar x_j))_j$ is an isomorphism $\Der_k(A)_q\cong\ker\mathcal J_q$. Consequently
\[
 \dim_k\Der_k(A)_q\ \ge\ \sum_{j=1}^n\dim_kA_{w_j+q}-\sum_{i=1}^m\dim_kA_{d_i+q}.
\]
\end{proposition}

\begin{proof}
A derivation is determined by its values on the generators $\bar x_j$, so the map is injective. Given $(a_j)\in\bigoplus_jA_{w_j+q}$, there is a unique $k$-derivation $\tilde D\colon P\to A$ (with $A$ a $P$-module through $P\to A$) with $\tilde D(x_j)=a_j$, namely $\tilde D(u)=\sum_j\overline{\pa u/\pa x_j}\,a_j$. It factors through $A$ if and only if $\tilde D(I)=0$, and since $\tilde D(uf_i)=\bar u\,\tilde D(f_i)+\overline{f_i}\,\tilde D(u)=\bar u\,\tilde D(f_i)$, this holds if and only if $\tilde D(f_i)=0$ for all $i$, i.e. $(a_j)\in\ker\mathcal J_q$. The induced derivation has weight $q$. The inequality is rank--nullity.
\end{proof}

Proposition~\ref{prop:jacobian-map} is the description used by the program of Section~\ref{sec:comp}, which lifts the computation to $P$; it is the graded form of the standard presentation of the module of derivations of a quotient ring as the kernel of the transposed Jacobian matrix.

\begin{corollary}\label{cor:top-range}
Let $q\ge0$.
\begin{enumerate}
\item If $\alpha(I)+q>\sigma(A)$, then $\Der_k(A)_q\cong\bigoplus_jA_{w_j+q}$; in other words every assignment of elements of degree $w_j+q$ to the variables extends to a derivation.
\item If $q>\sigma(A)-w_{\min}$, then $\Der_k(A)_q=0$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) The target of $\mathcal J_q$ is $\bigoplus_iA_{d_i+q}$, and $d_i+q\ge\alpha+q>\sigma$, so the target is zero. (2) The source is zero.
\end{proof}

\begin{example}\label{ex:power-max}
Let $A=k[x_1,\dots,x_n]/\fm^N$ with all weights $1$ and $N\ge2$. Then $\alpha=N$, $\sigma=N-1$, and $\Der_k(A)_{<0}=0$ by Corollary~\ref{cor:equigenerated} in characteristic zero. For every $q\ge0$, Corollary~\ref{cor:top-range}(1) applies, and
\[
 \dim_k\Der_k(A)=\sum_{q=0}^{N-2}n\dim_kA_{q+1}=n\,(\dim_kA-1)=n\Big(\binom{n+N-1}{n}-1\Big).
\]
Indeed, in this case every assignment $x_j\mapsto$ (element of $\fm_A$) defines a derivation, because a derivation maps $\fm^N$ into $\fm^{N-1}\fm_A$.
\end{example}

\subsection{Weight zero}
\begin{proposition}\label{prop:weight-zero}
Let $\operatorname{char}k=0$ and $A\neq k$.
\begin{enumerate}
\item The Euler derivation $E$ is a nonzero element of $\Der_k(A)_0$, and $[E,\delta]=q\delta$ for $\delta\in\Der_k(A)_q$.
\item If $I$ is a monomial ideal and no variable lies in $I$, then the derivations $x_j\pa/\pa x_j$, $1\le j\le n$, induce linearly independent elements of $\Der_k(A)_0$; hence $\dim_k\Der_k(A)_0\ge n$.
\item $\Der_k(A)_0$ is the Lie algebra of the linear algebraic group $\operatorname{Aut}_{\mathrm{gr}}(A)$ of grading-preserving automorphisms of $A$, a closed subgroup of $\prod_q\operatorname{GL}(A_q)$ with $q\le\sigma(A)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) $E$ acts on $A_q$ as $q$, and some $A_q$ with $q>0$ is nonzero; the bracket identity is Remark~\ref{rem:euler}. (2) $x_j\pa_j$ maps every monomial to a multiple of itself, so it preserves the monomial ideal $I$. If $\sum_jc_jx_j\pa_j$ induces zero on $A$, then evaluating at $\bar x_l\neq0$ gives $c_l\bar x_l=0$, so $c_l=0$. (3) A graded automorphism is determined by the images of the generators, which lie in the finite-dimensional spaces $A_{w_j}$; the conditions that the assignment respects the relations and is invertible are polynomial, so $\operatorname{Aut}_{\mathrm{gr}}(A)$ is a linear algebraic group. Its Lie algebra consists of the $k[\varepsilon]/(\varepsilon^2)$-points $\mathrm{id}+\varepsilon\delta$, and the condition that $\mathrm{id}+\varepsilon\delta$ be a graded algebra endomorphism of $A[\varepsilon]$ is exactly that $\delta$ is a derivation of weight $0$.
\end{proof}

\begin{corollary}\label{cor:min-gens-der}
Suppose $\Der_k(A)_{<0}=0$. Then $\fm_A\Der_k(A)\subseteq\bigoplus_{q>0}\Der_k(A)_q$, and the minimal number of generators of $\Der_k(A)$ as an $A$-module is
\[
 \mu_A(\Der_k(A))=\dim_k\Der_k(A)_0+\dim_k\big(\Der_k(A)_{>0}\big/\fm_A\Der_k(A)\big)\ge\dim_k\Der_k(A)_0 .
\]
In particular, in characteristic zero the Euler derivation does not lie in $\fm_A\Der_k(A)$, and $\mu_A(\Der_k(A))\ge n$ for monomial $I$ with no variable in $I$.
\end{corollary}

\begin{proof}
If $u\in A_t$ with $t>0$ and $\delta\in\Der_k(A)_q$ with $q\ge0$, then $u\delta$ has weight $t+q>0$. Hence $\fm_A\Der_k(A)\subseteq\Der_k(A)_{>0}$, and by the graded Nakayama lemma $\mu_A(\Der_k(A))=\dim_k\Der_k(A)/\fm_A\Der_k(A)$, which splits by weight as $\Der_k(A)_0\oplus\Der_k(A)_{>0}/\fm_A\Der_k(A)$. The last statements follow from Proposition~\ref{prop:weight-zero}.
\end{proof}

Without the hypothesis $\Der_k(A)_{<0}=0$, the products $u\delta$ with $\delta$ of negative weight can land in weight zero, and the weight-zero part need no longer inject into $\Der_k(A)/\fm_A\Der_k(A)$.

\subsection{The full derivation algebra of a boundary example}
We compute $\Der_k(A)$ completely for the simplest Chen--Yau algebras, to show where the negative part sits inside the whole.

\begin{proposition}\label{prop:CY2-full}
Let $\operatorname{char}k=0$, $W\ge2$, and give $k[x,y]$ the weights $(W,1)$. Let
\[
 A=k[x,y]/(x,y^{W-1})^2=k[x,y]/(x^2,xy^{W-1},y^{2W-2}).
\] Then $\dim_kA=3W-3$, $\alpha(I)=\sigma(A)=2W-2$, and
\begin{enumerate}
\item $\Der_k(A)_{-1}=k\cdot y^{W-1}\pa_x$ and $\Der_k(A)_{-s}=0$ for $s\ge2$;
\item for every $q\ge0$, every assignment $\bar x\mapsto a\in A_{W+q}$, $\bar y\mapsto b\in A_{1+q}$ extends to a derivation, so $\dim_k\Der_k(A)_q=\dim_kA_{W+q}+\dim_kA_{1+q}$;
\item $\dim_k\Der_k(A)=5W-6$, of which exactly one dimension has negative weight.
\end{enumerate}
\end{proposition}

\begin{proof}
A $k$-basis of $A$ is $\{y^b:0\le b\le2W-3\}\cup\{xy^b:0\le b\le W-2\}$, of size $3W-3$; the largest degree occurring is $W+W-2=2W-2$, attained by $xy^{W-2}$, so $\sigma(A)=2W-2$, and $\alpha(I)=\min\{2W,2W-1,2W-2\}=2W-2$.

(1) Proposition~\ref{prop:monomial-two} applies with $\gap(I)=W-1$, $b_r=2W-2$, $w=1$: the only admissible $e$ is $e=W-1$ (as $ew<W$ forces $e\le W-1$), giving $s=1$. Moreover $\dim\Der_k(A)_{-1}=1$ by part~(3) of that proposition.

(2) For $q\ge1$ this is Corollary~\ref{cor:top-range}(1), since $\alpha+q>\sigma$. For $q=0$ we check $\mathcal J_0=0$ directly. The components of $\mathcal J_0$ land in $A_{2W}=0$, $A_{2W-1}=0$, and $A_{2W-2}$; the last one is $(2W-2)\bar y^{2W-3}b$ with $b\in A_1=k\bar y$, which is a multiple of $\bar y^{2W-2}=0$. So $\mathcal J_0=0$ and Proposition~\ref{prop:jacobian-map} gives the claim.

(3) By (2), $\sum_{q\ge0}\dim\Der_k(A)_q=\dim_kA_{\ge W}+\dim_kA_{\ge1}$. Here $\dim_kA_{\ge1}=3W-4$, and $A_{\ge W}$ has basis $\{y^b:W\le b\le2W-3\}\cup\{xy^b:0\le b\le W-2\}$, of size $(W-2)+(W-1)=2W-3$. Adding the one negative dimension gives $(3W-4)+(2W-3)+1=5W-6$.
\end{proof}

For $W=2$ the algebra is $k[x,y]/\fm^2$ and $\Der_k(A)$ consists of all assignments of $x,y$ into $\fm_A=\langle\bar x,\bar y\rangle$, of dimension $4=5\cdot2-6$, in agreement with~(3). The computation shows that at the boundary of Theorem~\ref{thm:A} the negative part can be one-dimensional while the nonnegative part has dimension of the order of $\dim_kA$.
\section{Consequences in rational homotopy theory}\label{sec:top}

\subsection{Meier's criterion}
All spaces are pointed, connected and of the homotopy type of CW complexes; cohomology has rational coefficients. A fibration $X\to E\to B$ is \emph{orientable} if $\pi_1(B)$ acts trivially on $H^*(X)$; this holds when $B$ is simply connected. For such a fibration with $H^*(X)$ of finite type, the Serre spectral sequence has $E_2=H^*(B)\otimes H^*(X)$, and it collapses at $E_2$ if and only if the restriction $H^*(E)\to H^*(X)$ is surjective (the fibration is totally non-cohomologous to zero).

Let $H$ be a graded commutative $\QQ$-algebra. A derivation of degree $l$ is a linear map $\theta$ with $\theta(H^p)\subseteq H^{p+l}$ and $\theta(ab)=\theta(a)b+(-1)^{pl}a\theta(b)$ for $a\in H^p$. If $H$ is concentrated in even degrees, only even $l$ give nonzero derivations, and for even $l$ these are ordinary derivations.

\begin{theorem}[{Meier \cite[Lemma~2.5]{Meier}}]\label{thm:meier}
Let $X$ be a simply connected space with $H^*(X;\QQ)$ of finite type.
\begin{enumerate}
\item If $H^*(X;\QQ)$ has no nonzero derivation of negative degree, then the rational Serre spectral sequence of every orientable fibration with fibre $X$ collapses.
\item If $X$ is formal and the rational Serre spectral sequence collapses for every fibration with fibre $X$ and base a sphere, then $H^*(X;\QQ)$ has no nonzero derivation of negative degree. More precisely, if $\theta\neq0$ is a derivation of degree $-2k<0$ of $H^*(X;\QQ)$, then there is a fibration $X'\to E\to S^{2k+1}$ with $X'$ rationally equivalent to $X$ whose rational Serre spectral sequence does not collapse.
\end{enumerate}
\end{theorem}

The second statement is the content of Meier's proof of \cite[Lemma~2.5(b)]{Meier}: a negative derivation of $H^*(X)$ of degree $-2k$ lifts to a derivation $\tilde\theta$ of the minimal model $M_X$ of the formal space $X$, and the relative Sullivan algebra $(\Lambda u\otimes M_X,D)$ with $\deg u=2k+1$, $D=1\otimes d+u\otimes\tilde\theta$, models a fibration over $S^{2k+1}$ for which restriction to the fibre is not surjective. For rationally elliptic $X$ with positive Euler characteristic, Meier proved that collapse for all orientable fibrations is \emph{equivalent} to the vanishing of negative derivations \cite[Theorem~A]{Meier}.

\subsection{Weighted algebras as cohomology rings}
Let $A=\QQ[x_1,\dots,x_n]/I$ with weights $w_j$ be a graded Artinian algebra. Regrade it by putting $A$ in degree $2q$ for $A_q$; call the result $A^{\mathrm{ev}}$. Then $A^{\mathrm{ev}}$ is a graded commutative algebra concentrated in even degrees with $(A^{\mathrm{ev}})^0=\QQ$ and $(A^{\mathrm{ev}})^1=0$, and its derivations of degree $-2s$ are exactly the derivations of $A$ of weight $-s$.

\begin{lemma}\label{lem:realize}
Every such $A^{\mathrm{ev}}$ is isomorphic to $H^*(X;\QQ)$ for a simply connected formal rational space $X$. Conversely, if $X$ is simply connected with $H^*(X;\QQ)$ finite-dimensional and concentrated in even degrees, then $H^*(X;\QQ)\cong A^{\mathrm{ev}}$ for a weighted graded Artinian $A$, with $\QQ$-algebra generators $x_j$ of weight $w_j=\frac12\deg$.
\end{lemma}

\begin{proof}
The commutative differential graded algebra $(A^{\mathrm{ev}},0)$ is simply connected and of finite type, so it has a minimal Sullivan model $\Lambda V\to(A^{\mathrm{ev}},0)$, and the spatial realization $|\Lambda V|$ is a simply connected rational space whose minimal model is $\Lambda V$ \cite[\S\S12, 17]{FHT}, \cite{Sullivan}. Its rational cohomology is $H(\Lambda V)\cong A^{\mathrm{ev}}$, and it is formal because $\Lambda V$ is quasi-isomorphic to its cohomology with zero differential. The converse is clear: choose homogeneous algebra generators of $H^*(X;\QQ)$, of even degrees $2w_j$, and let $I$ be the kernel of the corresponding surjection from the weighted polynomial ring.
\end{proof}

\begin{remark}\label{rem:finite-complex}
Everything below concerns rational homotopy types, and a fibration of simply connected spaces with fibre $X$ can be rationalized fibrewise.
\end{remark}

\subsection{Collapse}
\begin{corollary}\label{cor:collapse}
Let $X$ be a simply connected space with $H^*(X;\QQ)\cong A^{\mathrm{ev}}$, where $A=\QQ[x_1,\dots,x_n]/I$ is a weighted graded Artinian algebra with maximal weight $W$ and weight gcd $g$. If one of the following holds:
\begin{enumerate}
\item $\alpha(I)>(\tau(I)-1)(W-g)$;
\item $W\alpha(I)>(W-g)\beta(I)$;
\item $I$ is generated by $m$ homogeneous polynomials of degrees $>(m-1)(W-1)$;
\end{enumerate}
then every orientable fibration $X\to E\to B$, in particular every fibration with simply connected base, has collapsing rational Serre spectral sequence; equivalently $H^*(E;\QQ)\cong H^*(B;\QQ)\otimes H^*(X;\QQ)$ as $H^*(B;\QQ)$-modules.
\end{corollary}

\begin{proof}
By Theorems~\ref{thm:tau}, \ref{thm:spread} and~\ref{thm:A}, $A$ has no negative-weight derivation, so $A^{\mathrm{ev}}$ has no derivation of negative even degree; odd-degree derivations vanish for parity reasons. Apply Theorem~\ref{thm:meier}(1). The module isomorphism is the Leray--Hirsch theorem.
\end{proof}

The point of Corollary~\ref{cor:collapse} is that $X$ need not be elliptic. If $\mu(I)>n$, then $H^*(X;\QQ)$ is not a complete intersection, and $X$ is not rationally elliptic: a rationally elliptic space with cohomology concentrated in even degrees has positive Euler characteristic and its cohomology is a complete intersection on even generators \cite[Proposition~32.16]{FHT}. For rationally elliptic $X$ with $\chi(X)>0$, Corollary~\ref{cor:collapse} is a special case of Halperin's conjecture, now proved by Ma \cite{MaHalperin}.

\begin{example}\label{ex:collapse-families}
\begin{enumerate}
\item Let $H=\QQ[x,y]/I_N$ with $\deg x=4$, $\deg y=2$ (weights $2,1$), where $N\ge4$ is even and $I_N$ is generated by all monomials of weight $N$ (it contains $x^{N/2}$ and $y^N$, so it is $\fm$-primary). Then $\tau(I_N)=1$, so every orientable fibration with fibre a space $X_N$ with $H^*(X_N;\QQ)\cong H$ is totally non-cohomologous to zero. Since $\mu(I_N)=N/2+1\ge3>2$, the space $X_N$ is not elliptic.
\item More generally, any ideal generated in a single weighted degree gives such fibres; for instance $H=\QQ[x_1,\dots,x_n]/(P_N)$ for any weights and any $N$ for which $(P_N)$ is $\fm$-primary. (For example $N$ divisible by all $w_j$.)
\item Let $H=\QQ[x,y,z]/I$ with $\deg x=6$, $\deg y=4$, $\deg z=2$ and $I=\bigoplus_{q\ge12}P_q$ as in Example~\ref{ex:tau-vs-mu}. Then $\tau=2$, $\alpha=12>2=(\tau-1)(W-g)$, so all orientable fibrations with fibre $X$, $H^*(X;\QQ)\cong H$, collapse. Here $\mu(I)=21$, and the bound of Conjecture~\ref{conj:CY} would require all relation degrees to exceed $40$.
\end{enumerate}
\end{example}

\subsection{Non-collapse at the boundary}
\begin{corollary}\label{cor:noncollapse}
For all $W\ge2$ and $r\ge2$ let $X_{W,r}$ be a simply connected formal space with
\[
 H^*(X_{W,r};\QQ)\cong\QQ[x,y]/(x,y^{W-1})^r,\qquad\deg x=2W,\ \deg y=2 .
\]
Then $H^*(X_{W,r};\QQ)$ has relations of degrees $\ge2(\mu-1)(W-1)$ with equality, and there is a fibration $X'\to E\to S^3$ with $X'\simeq_\QQ X_{W,r}$ whose rational Serre spectral sequence does not collapse. More generally, for $1\le s\le W-1$ the formal realization of $\QQ[x,y]/(x,y^{W-s})^r$ admits a non-collapsing fibration over $S^{2s+1}$.
\end{corollary}

\begin{proof}
By Example~\ref{ex:CY} and Proposition~\ref{prop:staircase-family}, the algebra has a nonzero derivation of weight $-s$, hence of degree $-2s$. Apply Theorem~\ref{thm:meier}(2) with $k=s$.
\end{proof}

\begin{example}\label{ex:wedge}
For $W=2$ and $r=2$ the algebra is $\QQ[x,y]/(x^2,xy,y^2)$ with $\deg y=2$, $\deg x=4$, the rational cohomology of $S^2\vee S^4$, which is formal. The derivation $\theta$ with $\theta(x)=y$, $\theta(y)=0$ has degree $-2$, and Meier's construction gives a fibration over $S^3$ with fibre $S^2\vee S^4$ (rationally) whose spectral sequence does not collapse. More generally, for any wedge $S^{2a}\vee S^{2b}$ with $a<b$ the linear map sending the top generator to the bottom one is a derivation of degree $2a-2b$, because all products vanish; this matches Theorem~\ref{thm:A}, since the relations $x^2,xy,y^2$ have degrees $2b,a+b,2a$ in weights $(b,a)$ and $2a\le2(b-1)=(3-1)(W-1)$.
\end{example}

\subsection{Comparison with Halperin's conjecture}
Halperin's conjecture concerns fibres $X$ that are rationally elliptic with $\chi(X)>0$; then $H^*(X;\QQ)$ is a complete intersection, $\mu=n$, and by Ma's theorem \cite[Main Theorem~A]{MaHalperin} there is never a negative derivation. Theorem~\ref{thm:A} with $m=n$ gives an independent proof of the conjecture for fibres whose relations have degrees above $2(n-1)(W-1)$ (in topological degrees, with generators in degrees $\le2W$). For example, if the generators of $H^*(X;\QQ)$ have degrees at most $2W$ and the relations all have the same degree, every orientable fibration with fibre $X$ is totally non-cohomologous to zero. Lupton \cite{Lupton98} surveys reformulations of Halperin's conjecture, for example in terms of formality of the base and total space; Amann and Kapovitch \cite{AmannKapovitch} study how formality passes between base and total space of fibrations whose fibre is formal and elliptic. Our results provide many non-elliptic fibres without negative derivations, to which Meier's Lemma~2.5(a) applies but for which no analogue of the Amann--Kapovitch results is known to us.
\section{An exact computational check}\label{sec:comp}

The theorems above have complete proofs, and nothing in them depends on computation. As an independent safeguard against errors in statements, signs and boundary cases, we checked them on a large number of explicit algebras by exact linear algebra. This section describes the check and its outcome.

\subsection{What is computed}
Given weights $w_1,\dots,w_n$, a prime $p$, and weighted homogeneous polynomials $f_1,\dots,f_m$ with coefficients in $\FF_p$, the program computes, by Gaussian elimination over $\FF_p$ in each degree:
\begin{enumerate}
\item bases of $I_q$ for all $q$ up to a bound exceeding $\sigma(A)+W$, where $I=(f_1,\dots,f_m)$;
\item $\sigma(A)$, and the numbers $\dim_k(I/\fm I)_q$, hence $\mu(I)$, $\tau(I)$, $\alpha(I)$, $\beta(I)$;
\item for each $1\le s\le W$, the dimension of $\Der_k(A)_{-s}$, using Lemma~\ref{lem:lift}: the unknowns are the coefficients of $D(x_j)\in P_{w_j-s}$, the linear conditions are $D(f_i)\in I_{d_i-s}$, and the dimension of the solution space is reduced by $\sum_j\dim_kI_{w_j-s}$, the dimension of the space of derivations inducing zero.
\end{enumerate}
Note that step~(3) does not use Corollary~\ref{cor:lift-m}; constant values $D(x_j)$ are allowed, so the computation also detects derivations that would be excluded by Lemma~\ref{lem:noconst}.

The main runs use $p=1000003$, which exceeds $\sigma(A)+W$ by a wide margin in every example, so by Theorem~\ref{thm:charp} all statements of Section~\ref{sec:main} are predicted to hold verbatim over $\FF_p$; the random coefficients are drawn from $\FF_p$. Runs with small primes test the characteristic-$p$ statements themselves.

\subsection{Families}
\begin{enumerate}
\item \emph{Staircase families.} All ideals $(x,y^{W-s})^{r}$ with weights $(W,1)$, $2\le W\le5$, $1\le r\le4$, $1\le s\le W-1$, and the padded three-variable versions of Proposition~\ref{prop:padding}. The computed dimensions agree with Proposition~\ref{prop:monomial-two} in every case; Table~\ref{tab:CY5} lists the case $W=5$.
\item \emph{Random staircases in two variables.} Four hundred random monomial ideals $(x^{a_0},x^{a_1}y^{b_1},\dots,y^{b_r})$ with random weights $W\in[2,6]$, $w\in[1,W]$, $r\in[1,4]$, random decreasing $a_k$ and random gaps in $[1,4]$. For each of the resulting $1138$ pairs $(I,s)$ the computed $\dim\Der_{-s}$ was compared with the prediction of Proposition~\ref{prop:monomial-two}: there were no mismatches, and $52$ pairs had a nonzero derivation.
\item \emph{Random ideals in two and three variables.} $1273$ algebras with random weights in $[1,4]$, $n\in\{2,3\}$, of three kinds: ideals generated by pure powers and random forms; staircase ideals in $x_1,x_n$ with gaps chosen to allow a derivation, padded by pure powers; and images of such ideals under random graded automorphisms (substituting for each $x_j$ a random combination of monomials of weight $w_j$), which produces non-monomial ideals.
\end{enumerate}

\subsection{Results}
In the $1273$ random algebras of family~(3), $439$ have a nonzero negative-weight derivation. The hypothesis of Theorem~\ref{thm:A} holds in $405$ cases, that of Theorem~\ref{thm:tau}(3) in $499$ cases, and that of Theorem~\ref{thm:spread} in $330$ cases. In none of these does a negative derivation occur. Moreover, for every $s$ with $\Der_{-s}\neq0$ the graded inequality $\alpha(I)\le(\tau(I)-1)(W-s)$ of Theorem~\ref{thm:tau}(1) holds; in two variables every algebra with a negative derivation has $\tau\ge3$ (Theorem~\ref{thm:two}(4)); and in $201$ of the algebras with a negative derivation the equality $\alpha(I)=(\tau(I)-1)(W-g)$ holds, so the sample probes the boundary densely and includes equality cases that are not monomial in the given coordinates. Finally no example contradicted the refined threshold $(\mu-n+1)(W-g)$ of Question~\ref{q:refined}.

For positive characteristic we ran the same random family over $\FF_p$ for $p\in\{5,7,11,13,17\}$ (about $670$ algebras each). Whenever $p>\sigma(A)+W$ and one of the degree hypotheses held, no negative derivation was found, as predicted by Theorem~\ref{thm:charp}; for $p=5$ one algebra satisfying a degree hypothesis but with $p\le\sigma(A)+W$ did have a negative derivation. We also computed $k[x,y]/(x^N,y^3)$ with weights $(W,1)$ for $1\le W\le3$, $2\le N\le12$ and $p\in\{5,7,11,13\}$: negative derivations occur exactly when $p\mid N$ (for instance $\pa/\pa x$ when $N=p$ or $N=2p$), all of which have $p\le\sigma(A)+W$.

The program is a few hundred lines of C++ with exact arithmetic modulo a prime and no floating point; runs take seconds to a few minutes.
\section{Open problems}\label{sec:open}

\subsection{Dependence on the number of variables}
By Theorem~\ref{thm:sharp-all}, the Chen--Yau threshold $(m-1)(W-1)$ is optimal when the number of variables is free, and it is attained with $n=2$. For fixed $n\ge3$ the padded examples of Proposition~\ref{prop:padding} only reach $\alpha=(\mu-n+1)(W-1)$, and for $\mu=n$ Ma's theorem \cite{MaHalperin} shows that no threshold is needed at all.

\begin{question}\label{q:refined}
Let $\operatorname{char}k=0$ and let $A=P/I$ be a graded Artinian quotient of a weighted polynomial ring in $n$ variables. Is it true that
\[
 \alpha(I)>(\mu(I)-n+1)(W-g)\quad\Longrightarrow\quad\Der_k(A)_{<0}=0\ ?
\]
\end{question}

For monomial ideals this follows from Theorem~\ref{thm:fixedmon}, since a nonzero component requires $s\ge g$. For $n=2$ this is Theorem~\ref{thm:A} combined with Lemma~\ref{lem:scaling}, and Proposition~\ref{prop:padding} shows that the constant would be attained for every $n$ and every $\mu\ge n+1$. For $\mu=n$ it would be weaker than Ma's theorem. The computations of Section~\ref{sec:comp} found no counterexample in two and three variables. The descent of Section~\ref{sec:descent} does not see $n$: a chain of generators of length $r$ costs $r(W-s)$ regardless of how many variables are involved. A proof would have to show that a long chain forces many generators beyond those needed for $\fm$-primariness, perhaps by applying the descent to the $n-1$ variables not of maximal slope.

\subsection{Two distinct degrees}
By Theorem~\ref{thm:two}(4), in two variables a negative derivation forces at least three distinct generator degrees, and Theorem~\ref{thm:tau} shows that one degree never suffices.

\begin{question}\label{q:tau2}
Let $\operatorname{char}k=0$ and $n\ge3$. If the minimal generators of an $\fm$-primary homogeneous ideal $I$ have only two distinct degrees, must $\Der_k(P/I)_{<0}=0$?
\end{question}

Theorem~\ref{thm:fixedmon} answers this affirmatively for monomial ideals in any number of variables. The following partial result reduces Question~\ref{q:tau2} to a statement about nilpotents.

\begin{proposition}\label{prop:tau2-reduced}
Let $k$ be algebraically closed of characteristic zero, let $I$ be $\fm$-primary with $\tau(I)=2$ and minimal generator degrees $d_1<d_2$, and let $D$ be a lift, with $D(I)\subseteq I$ and $D(\fm)\subseteq\fm$, of a derivation of weight $-s<0$. Put $J=(I_{d_1})$. Then $D(I_{d_1})=0$, $D(J)\subseteq J$, $D(I_{d_2})\subseteq J$, and $D(x_j)\in\sqrt J$ for every $j$.
\end{proposition}

\begin{proof}
$D(I_{d_1})\subseteq I_{d_1-s}=0$, hence $D(uv)=D(u)v\in J$ for $v\in I_{d_1}$, so $D(J)\subseteq J$; and $D(I_{d_2})\subseteq I_{d_2-s}=J_{d_2-s}$ because in degrees below $d_2$ the ideal $I$ is generated by $I_{d_1}$. Let $\Phi=\exp(tD)$ and, for $v\in k^n$ and $t\in k$, put $t\cdot v=(\Phi(x_j)(v))_j$, where $\Phi(x_j)(v)\in k[t]$ denotes evaluation of the coefficients at $v$. Since $\Phi$ is a homomorphism, $u(t\cdot v)=\Phi(u)(v)$ for all $u\in P$. Let $X=V(J)\subseteq k^n$. If $v\in X$ then $t\cdot v\in X$ for all $t$, by Proposition~\ref{prop:exp}(4). For $f\in I_{d_2}$ we have $Df\in J$ and $D^\ell f\in J$ for $\ell\ge1$, so $\Phi(f)-f\in J[t]$ and $f(t\cdot v)=f(v)$ for $v\in X$.

Suppose that for some $v\in X$ the polynomial curve $t\mapsto t\cdot v$ is not constant. Let $u_j(t)=\Phi(x_j)(v)$, $c_j=\deg_tu_j$ (with $c_j=-\infty$ if $u_j=0$), and $\nu=\max_jc_j/w_j>0$. Choose an integer $L\ge1$ with $L\nu\in\ZZ$ (possible since $\nu\in\QQ$), and consider
\[
 \gamma_j(\zeta)=\zeta^{L\nu w_j}\,u_j(\zeta^{-L}),
\]
a polynomial in $\zeta$ because $\deg u_j\le\nu w_j$. For $\zeta\neq0$, $\gamma(\zeta)$ is obtained from the point $\zeta^{-L}\cdot v\in X$ by the weighted scaling $x_j\mapsto\zeta^{L\nu w_j}x_j$, which preserves the homogeneous ideal $J$ and hence $X$. So $\gamma(\zeta)\in X$ for $\zeta\neq0$, and since $X$ is closed, also $\gamma(0)\in X$. The point $\gamma(0)$ has $j$-th coordinate equal to the leading coefficient of $u_j$ if $c_j=\nu w_j$ and $0$ otherwise, so $\gamma(0)\neq0$. For $f\in I_{d_2}$ and $\zeta\neq0$,
\[
 f(\gamma(\zeta))=\zeta^{L\nu d_2}f(\zeta^{-L}\cdot v)=\zeta^{L\nu d_2}f(v),
\]
which tends to $0$; so $f(\gamma(0))=0$. Hence $\gamma(0)$ is a nonzero common zero of $I_{d_1}$ and $I_{d_2}$, that is of $I$, contradicting $\fm$-primariness. Therefore $t\cdot v=v$ for all $v\in X$ and $t$; the coefficient of $t$ gives $D(x_j)(v)=0$ on $X$, and $D(x_j)\in\sqrt J$ by the Nullstellensatz.
\end{proof}

So for $\tau(I)=2$ a negative derivation moves the variables only into the nilradical of $P/J$. If $J$ is radical, $D(x_j)\in J\subseteq I$ for all $j$ and the derivation of $A$ is zero; thus Question~\ref{q:tau2} has a positive answer whenever the lowest-degree part of $I$ generates a radical ideal. In two variables the remaining non-reduced case is handled by the argument of Theorem~\ref{thm:two}(4).

\subsection{Equality cases}
Proposition~\ref{prop:equality-two} classifies the monomial equality cases in two variables; Question~\ref{q:two-normal-form} asks whether this covers all equality cases in two variables.

\begin{question}\label{q:equality}
Describe all graded Artinian quotients with $\alpha(I)=(\tau(I)-1)(W-s)$ and $\Der_k(A)_{-s}\neq0$. In particular, along the descent chain of Theorem~\ref{thm:descent} all inequalities are then equalities; does this force $I$ to contain, after a graded change of coordinates, an ideal of the form $(x_1^{a_0},x_1^{a_1}u,\dots,u^r)$ with $u$ of weight $W-s$ annihilated by $D$?
\end{question}

\subsection{Positive characteristic}
Theorem~\ref{thm:charp} needs $p>\sigma(A)+W$, which is sharp for $k[x]/(x^p)$ but presumably not in general.

\begin{question}\label{q:charp}
Find the optimal function $\pi(\alpha,\tau,W)$ such that $p>\pi$ and $\alpha(I)>(\tau(I)-1)(W-g)$ imply $\Der_k(A)_{<0}=0$ in characteristic $p$. Can $\sigma(A)$ be replaced by $\beta(I)$?
\end{question}

The examples of Theorem~\ref{thm:charp-counter} are built from $p$-th powers, and they suggest that the relevant quantity might be the largest exponent of a variable that occurs in a minimal generator rather than the socle degree.

\subsection{Local versions}
Conjecture~\ref{conj:CY} concerns graded algebras. For a local Artinian $k$-algebra $(A,\fm_A)$ one can ask for the existence of a positive grading without negative derivations; Liu, Yau and Zuo give a criterion in terms of the adjoint spectrum of a derivation \cite{LYZ}. It would be interesting to combine their criterion with Theorems~\ref{thm:tau} and~\ref{thm:spread}, which are formulated in terms of numerical invariants that make sense for local algebras with a chosen grading.

\subsection{Topology}
For formal $X$, Meier's Lemma (Theorem~\ref{thm:meier}) shows that the vanishing of negative derivations of $H^*(X;\QQ)$ is equivalent to collapse for all orientable fibrations with fibre $X$, so our bounds and their sharpness transfer completely.

\begin{question}\label{q:top}
Let $X$ be a simply connected non-formal space with $H^*(X;\QQ)$ finite-dimensional and evenly graded, and suppose $H^*(X;\QQ)$ has a nonzero negative derivation. Must some orientable fibration with fibre $X$ have a non-collapsing rational Serre spectral sequence?
\end{question}

For rationally elliptic $X$ with $\chi(X)>0$ the space is formal, and the question does not arise. For non-elliptic $X$ the answer would tell whether Corollary~\ref{cor:noncollapse} extends to all spaces with the cohomology rings of Example~\ref{ex:CY}.
\appendix
\section{Table of negative derivations of the Chen--Yau families}\label{app:tables}

Table~\ref{tab:CYall} lists, for $2\le W\le5$, $1\le s\le W-1$ and $2\le r\le4$, the invariants of
\[
 A=k[x,y]/(x,y^{W-s})^r,\qquad \wt(x)=W,\ \wt(y)=1,
\]
together with $\dim_k\Der_k(A)_{-t}$ for $1\le t\le W-1$ (and $\Der_k(A)_{-t}=0$ for $t\ge W$ by Corollary~\ref{cor:lift-m}). Here $\mu=r+1$ and $\tau=r+1$. The entries were computed by the exact linear algebra of Section~\ref{sec:comp} over $\FF_{1000003}$ and agree with Proposition~\ref{prop:monomial-two}: the staircase has $\gap(I)=W-s$ and $b_r=r(W-s)$, so $\Der_k(A)_{-t}\neq0$ if and only if $W-s\le W-t<r(W-s)$, that is, $t\le s$ and $W-t<r(W-s)$. In every row $\alpha=r(W-s)$, and the row with $s=1$ is the extremal example $\alpha=(\mu-1)(W-1)$ of Theorem~\ref{thm:optimal}. The rows with $s\ge2$ satisfy $\alpha=(\tau-1)(W-s)$, the equality case of the graded bound of Theorem~\ref{thm:tau}(1).

\begin{table}[ht]
\centering
\small
\begin{tabular}{cccccc|cccc}
$W$ & $s$ & $r$ & $\alpha$ & $\beta$ & $\sigma$ & $t=1$ & $t=2$ & $t=3$ & $t=4$\\
\hline
2 & 1 & 2 & 2 & 4 & 2 & 1 &  &  &  \\
2 & 1 & 3 & 3 & 6 & 4 & 1 &  &  &  \\
2 & 1 & 4 & 4 & 8 & 6 & 1 &  &  &  \\
3 & 1 & 2 & 4 & 6 & 4 & 1 & 0 &  &  \\
3 & 2 & 2 & 2 & 6 & 3 & 0 & 1 &  &  \\
3 & 1 & 3 & 6 & 9 & 7 & 1 & 0 &  &  \\
3 & 2 & 3 & 3 & 9 & 6 & 1 & 1 &  &  \\
3 & 1 & 4 & 8 & 12 & 10 & 1 & 0 &  &  \\
3 & 2 & 4 & 4 & 12 & 9 & 1 & 1 &  &  \\
4 & 1 & 2 & 6 & 8 & 6 & 1 & 0 & 0 &  \\
4 & 2 & 2 & 4 & 8 & 5 & 1 & 1 & 0 &  \\
4 & 3 & 2 & 2 & 8 & 4 & 0 & 0 & 1 &  \\
4 & 1 & 3 & 9 & 12 & 10 & 1 & 0 & 0 &  \\
4 & 2 & 3 & 6 & 12 & 9 & 1 & 1 & 0 &  \\
4 & 3 & 3 & 3 & 12 & 8 & 0 & 1 & 1 &  \\
4 & 1 & 4 & 12 & 16 & 14 & 1 & 0 & 0 &  \\
4 & 2 & 4 & 8 & 16 & 13 & 1 & 1 & 0 &  \\
4 & 3 & 4 & 4 & 16 & 12 & 1 & 1 & 1 &  \\
5 & 1 & 2 & 8 & 10 & 8 & 1 & 0 & 0 & 0 \\
5 & 2 & 2 & 6 & 10 & 7 & 1 & 1 & 0 & 0 \\
5 & 3 & 2 & 4 & 10 & 6 & 0 & 1 & 1 & 0 \\
5 & 4 & 2 & 2 & 10 & 5 & 0 & 0 & 0 & 1 \\
5 & 1 & 3 & 12 & 15 & 13 & 1 & 0 & 0 & 0 \\
5 & 2 & 3 & 9 & 15 & 12 & 1 & 1 & 0 & 0 \\
5 & 3 & 3 & 6 & 15 & 11 & 1 & 1 & 1 & 0 \\
5 & 4 & 3 & 3 & 15 & 10 & 0 & 0 & 1 & 1 \\
5 & 1 & 4 & 16 & 20 & 18 & 1 & 0 & 0 & 0 \\
5 & 2 & 4 & 12 & 20 & 17 & 1 & 1 & 0 & 0 \\
5 & 3 & 4 & 8 & 20 & 16 & 1 & 1 & 1 & 0 \\
5 & 4 & 4 & 4 & 20 & 15 & 0 & 1 & 1 & 1 \\
\end{tabular}
\caption{Invariants and $\dim_k\Der_k(A)_{-t}$ for $A=k[x,y]/(x,y^{W-s})^r$ with weights $(W,1)$.}\label{tab:CYall}
\end{table}

The table also exhibits a phenomenon not visible from the vanishing theorems: for fixed $W$ and $s$, the set of weights $t$ in which negative derivations occur grows with $r$ until it fills the interval $\{t:\,1\le t\le s\}$, and it does so as soon as $r(W-s)>W-1$. For instance for $W=5$, $s=4$ the ideal is $\fm^r$ in the variables $x,y$ with weights $(5,1)$; there is a derivation of weight $-t$ for $t\in\{4\}$, $\{3,4\}$, $\{2,3,4\}$ when $r=2,3,4$. The derivation of weight $-t$ is $y^{W-t}\pa_x$, and it survives in $A$ exactly when $y^{W-t}\notin I$.

The three-variable padded families $k[x,y,z]/((x,y^{W-1})^r+(z^{rW}))$ with weights $(W,1,1)$, in the spirit of Proposition~\ref{prop:padding}, were computed in the same way for $2\le W\le4$ and $r\in\{2,3\}$; in each case $\mu=r+2$, $\tau=r+1$, $\alpha=r(W-1)$, and $\dim\Der_k(A)_{-1}=1$, $\Der_k(A)_{-t}=0$ for $t\ge2$.

\end{document}